\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Opt}{Opt}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pj}{\mathbb P}
\title{Universality and barriers for\\flat-spectrum symmetric tensors}
\author{Jonathan Alter}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every projective variety over the rationals with a real point is the full space of best rank-one approximations of a fully symmetric rational cubic tensor whose three unfoldings have identical positive scalar row Gram matrices. The same tensor realizes its real and complex point loci, with known minimum squared error one, explicit metric and field-point recovery, and rational common-limit families with fixed Gram matrices. Homogeneous arithmetic circuits admit an $O(S^4)$-coordinate global quadratic scheme compiler, preserving nilpotents and arbitrary base change, with a quadratic bound at bounded formal degree. Canonical actual stationary strata recover the paired schemes; the full loss Hessian detects tangent dimension, and an explicit analytic residual ideal recovers the source scheme locally. Functorial linear maps realize projective morphisms and finite categories, subject to quantitative metric obstructions.

For full projective products and smooth constrained sources under the stated hypotheses, exact affine squared-error levels admit simultaneous retractions to prescribed polynomial sublevels, with full symmetry and perfect conditioning. The complex-source version retains both genuine field loci; the real-source version realizes its real locus in both fields. The explicit full-product construction has deterministic polynomial bit cost in the ordered Veronese size; uniform compact algebraic families have common affine calibration. For any given semialgebraic parameter family of increasing diagrams, one fixed tensor realizes every fiber under possibly discontinuous bounded reindexing, and finite paired diagrams at genuine critical levels. Continuous reindexing has algebraic and parameter-stability obstructions, including undecidability at a single closed birth. A full-axis two-projector criterion gives decidable prescribed-profile recognition and dimension-dependent terminal connectivity, and explains why a common real/complex source cannot continuously approach the cone tip from below. An exact metric-valued disk-bundle quotient models the entire array filtration; its full-axis metric isomorphism class is precisely the two-factor orthogonal orbit of the slice plane. Even one strictly relaxed chord-metric level determines the complete tensor orbit and numerical threshold, and a finite boundary-marked distance sample certifies it. Further size, metric and exponential bit-robustness bounds quantify the limitations of these universality laws.
\end{abstract}

\noindent\textbf{AI disclosure.} This research was directed by Jonathan Alter. The mathematics, proofs, checking, literature exploration and manuscript preparation were generated by ChatGPT and other AI research agents under the author's direction. No independent human verification of the proofs is claimed.

\paragraph{Organization of the submission.}
This focused article contains the central construction and rigidity proofs. Detailed proofs of the additional statements identified below are in the accompanying \emph{Proof Companion} (\texttt{proof\_companion.pdf} and its complete LaTeX source, included in the same submission). References to the companion give its numbered theorem or section, starting page and source label. The companion contains complete proofs of the entire set of results, including the quantitative and parameter constructions. Throughout, the approximation is the unrestricted ordinary rank-at-most-one approximation of actual arrays, and the metric is the ambient Frobenius chord metric unless stated otherwise.
\section{Main theorem}
For $\F=\R$ or $\C$, write $\Opt_\F(T)$ for the set of nearest rank-at-most-one arrays to $T$ in Frobenius norm, Hermitian over $\C$. The factors in this optimization are unrestricted. The notation $T_{(j)}$ denotes the mode-$j$ unfolding, with mode $j$ indexing rows.

\begin{theorem}[Universal symmetric optimizer spaces]\label{thm:main}
For every finite list of projective varieties $V_i/\Q$ with real points, there are positive integers $N,h$ and fully symmetric rational tensors $T_i\in\Q^{N\times N\times N}$ such that
\[
T_{i,(j)}T_{i,(j)}^\top=\frac{h^2+1}{Nh^2}I_N
\qquad(j=1,2,3).
\]
Their minimum squared error is exactly one over both fields. There are semialgebraic homeomorphisms
\[
V_i(\F)\longrightarrow\Opt_\F(T_i)
\]
compatible with complex conjugation. For every subfield $K\subseteq\R$, the real map identifies $V_i(K)$ with the real optimizers whose array entries lie in $K$.
\end{theorem}

Thus even the complete three unfolding spectra, together with the known strictly positive optimum, do not determine the optimizer topology. For example, a rational point and a full projective line produce identical Gram matrices but respectively a point and a sphere as complex optimizer spaces. Theorem~\ref{thm:family} strengthens this observation to a common-limit rational family. The hypotheses concern ordinary approximation, not a constrained symmetric-factor optimization. Theorem~\ref{thm:scheme} gives a global polynomial-size scheme embedding for homogeneous circuit inputs, and Corollary~\ref{cor:effective} makes the dense tensor construction deterministic polynomial time. The algebraic scheme assertion initially concerns an auxiliary incidence space. Sections~\ref{sec:critical} and~\ref{sec:hessian} identify exactly what the actual stationary equations and Hessian recover, and isolate a necessary limit at nonreduced points.

\section{A cubic that detects product vectors}
Write $S(a,b,w)$ for the complex trilinear form represented by a real symmetric tensor. Its spectral norm is the largest modulus on unit triples. We give the degree-three norm-attainment argument (compare Carando and Rodr\'iguez~\cite{CR}, and the classical symmetry principle~\cite{Banach}).
\begin{lemma}\label{lem:coll}
Every maximizing unit triple for a nonzero symmetric cubic over $\C$ is collinear. In particular its spectral norm is $\max_{\|z\|=1}|S(z,z,z)|$.
\end{lemma}
\begin{proof}
Normalize the spectral norm to one. Suppose $S(a,b,w)=1$ for independent unit $a,b$ and unit $w$. Opposite phases make $a^*b$ real without changing the value. Equality in Cauchy--Schwarz yields $S(a,\cdot,w)=\bar b$ and $S(b,\cdot,w)=\bar a$ in coefficient coordinates. The orthonormal vectors
\[
u=\frac{a+b}{\|a+b\|},\qquad v=\frac{i(a-b)}{\|a-b\|}
\]
therefore satisfy $S(u,u,w)=S(v,v,w)=1$ and $S(u,v,w)=0$. Every real unit combination $p$ of $u,v$ satisfies $S(p,p,\cdot)=\bar w$ by Cauchy equality. Polarization gives $S(u,v,\cdot)=0$. Symmetry now gives $\bar w^\top v=S(u,u,v)=0$, and likewise $\bar w^\top u=0$. For $|t|=1$, the polynomial $S(u+tw,u+tw,u+tw)$ has modulus at most $2^{3/2}$, whereas its linear coefficient $3S(u,u,w)$ is $3$. Fourier averaging contradicts this bound. Permuting factors proves the assertion.
\end{proof}

Let $H$ be a rational subspace of $k\times k$ matrices, identified with vectors in $\F^k\otimes\F^k$. On the space of $k^2\times k^2$ matrices, of dimension $m=k^4$, define
\[
D(Y)=P_HYP_H,\qquad (Z^\Gamma)_{ij,ab}=Z_{ib,aj},\qquad
f_0(Z)=\tfrac12\bigl(\tr Z^3+\tr((Z^\Gamma)^3)\bigr).
\]
Here $P_H$ is orthogonal projection, rational by the basis formula $B(B^\top B)^{-1}B^\top$. The map $D$ is an orthogonal projector and $\Gamma$ permutes entries. The cubic $f_H=f_0\circ D$ has rational symmetric tensor coefficients by polarization.

\begin{lemma}\label{lem:trace}
On the complex unit sphere $|f_H|\le1$. Equality holds exactly at phases times $vv^*$ for unit product vectors $v\in H$.
\end{lemma}
\begin{proof}
For any matrix $Z$,
\[
|\tr Z^3|\le\|Z^2\|_F\|Z\|_F
\le\|Z\|_{\rm op}\|Z\|_F^2\le\|Z\|_F^3.
\]
At unit equality, equality in the last inequality forces rank one. Writing $Z=ab^*$ for unit factors then gives $|b^*a|=1$. The average defining $f_H$ attains unit modulus only if $DY=Y$ and both trace bounds are tight. Thus $Y$ is a phase times $vv^*$, $v\in H$. Reshape $v$ into a matrix $V$. The entries of $(vv^*)^\Gamma$ are $V_{ib}\overline V_{aj}$; up to row and column permutations its matrix rank is $\rank(V)^2$ (the Kronecker product formula). Hence $v$ is a product. Conversely, the projector on $a\otimes b$ is carried by $\Gamma$ to the projector on $a\otimes\bar b$, so both cubic trace values are one for unit $a,b$.
\end{proof}

\section{Symmetric Gram completion}
\begin{lemma}[No new maximizers]\label{lem:completion}
For fixed $k$ there are positive integers $N,h$ such that every $f_H$ above extends to a symmetric cubic $g_H$ in $N$ variables with all row Gram matrices $cI_N$, where $c=(h^2+1)/N$. On the complex unit sphere $|g_H|\le1$, strictly if an added coordinate is nonzero. Its coefficients are rational polynomials in entries of $D$, with constants independent of $H$.
\end{lemma}
\begin{proof}
Let $R$ be the first unfolding of the tensor of $f_0$, $F=D\otimes D$, and $G=DRFR^\top D$ its compressed core Gram matrix. Fix integer $C>1+\|R\|_{\rm op}^2$. First allow any rational $C\le c\le2C+3$. The positive decomposition
\[
cI-G=c(I-D)+D(cI-RR^\top)D+DR(I-F)R^\top D
\]
gives columns $q_\ell$ with $2\sum_\ell q_\ell q_\ell^\top=cI-G$. Specifically take $(I-D)a_j$, $Db_j$, and two copies of $DR(I-F)e_j/2$, where $e_j$ range over the standard basis of dimension $m^2$, and
\[
\sum_j a_ja_j^\top=cI/2,\qquad
\sum_j b_jb_j^\top=(cI-RR^\top)/2.
\]
A rational positive definite matrix of size $m$ has a decomposition into $4m$ rational outer products: elimination gives a rational triangular factor and positive rational diagonal pivots; each pivot is a sum of four rational squares by Lagrange's theorem on clearing a square denominator. Allowing zero columns gives the fixed count $J=8m+2m^2$.

Each $c-\|q_\ell\|^2$ is a sum of rational polynomial squares in $D$ with term count bounded solely by $m$. For the first two types, use the complementary projector and $\|a_j\|^2,\|b_j\|^2\le c/2$, which follow from column domination. For the third type, set $y=(I-F)e_j$ and use
\[
c-\|DRy\|^2=c\|Fe_j\|^2+y^\top(cI-R^\top R)y+\|(I-D)Ry\|^2.
\]
Divide by four and add $3c/4$. The fixed positive rational factors and positive definite matrix are again treated by four-square elimination. These are polynomial identities evaluated on real projectors.

Choose an odd positive integer $s$, sufficiently large in terms of the preceding term-count bound, and put $p=3s^2$, $L=3sd$ for a positive integer $d$ to be chosen. For each $\ell$ introduce $L^2$ disjoint pairs of variables $a_{\ell\nu},b_{\ell\nu}$. Now fix
\[
N=m+2JL^2,\qquad h=\lceil\sqrt{CN}\rceil,\qquad c=(h^2+1)/N.
\]
The resulting $c$ is in the indicated range, since $c\le C+2\sqrt{C/N}+2/N\le2C+3$. Write $x$ for the core vector and add the mixed terms
\[
\frac{6}{L}\sum_{\ell,\nu}(q_\ell^\top x)a_{\ell\nu}b_{\ell\nu}.
\]
Each permutation of these three indices has tensor entry equal to the relevant core coefficient of $q_\ell/L$. Consequently the core Gram increases by $2\sum_\ell q_\ell q_\ell^\top$. Each added row receives squared norm $2\|q_\ell\|^2/L^2$ from its pair; distinct rows have disjoint ordered column pairs.

To complete the added rows, for each $\ell$ and each side of its pairs independently arrange the $L^2=3pd^2$ variables in three lists $A_i,B_i,C_i$ of $d\times d$ matrices indexed modulo $p$. Add the cubic
\[
6\sum_{i,j\bmod p}\alpha_{i+2j}\tr(A_i B_j C_{i+j}),
\qquad
\sum_{r\bmod p}\alpha_r^2=\frac{c-2\|q_\ell\|^2/L^2}{2d}.
\]
The coefficients $\alpha_r$ can be rational polynomials in $D$: the numerator equals $c(1-2/L^2)+2(c-\|q_\ell\|^2)/L^2$. The square decompositions already described, with positive rational scalar factors also written as four squares, use a bounded number of terms independent of $s,d,c$. Choose $p$ to accommodate that bound and use zeros in unused positions. This explains why $s$ can be fixed before $d,c$.

Two distinct block triples share at most one block, because any two of their indices determine the third. Within a triple, two entries in distinct blocks determine the third whenever they occur in the trace. Accordingly distinct unfolding rows have disjoint ordered column pairs in these terms. Each entry occurs with $d$ choices of the remaining summation index, and two column orders. In each of the three roles, the incident colors $i+2j$ traverse all residues once: $2$ is invertible modulo $p$, and at fixed $i+j$ the color is $(i+j)+j$. This adds exactly $2d\sum_r\alpha_r^2$ to each squared row norm. Same-side column pairs in this part are disjoint from opposite-side pairs and core-containing pairs used earlier. Core-core pairs are also disjoint from all these new pairs. The row Gram is therefore exactly $cI_N$ in the first mode and hence all modes by symmetry.

For the norm bound let $a=\|x\|$ and $b$ be the norm of all added coordinates, so that $a^2+b^2=1$. The mixed part has modulus at most $3\sqrt c\,ab^2/L$ by Cauchy--Schwarz and $2|a_{\ell\nu}b_{\ell\nu}|\le|a_{\ell\nu}|^2+|b_{\ell\nu}|^2$. At a fixed color, the list triples form a matching. The trace bound by the product of Frobenius norms, followed by H\"older and the Euclidean norm bound, gives a sum of absolute trace values at most the cube of the norm on that side of the pairs. Summing the cubes over all sides costs at most $b^3$. Cauchy--Schwarz over colors, and the displayed sum of squared coefficients, give
\[
|g_H|\le a^3+\frac{3\sqrt c}{L}ab^2+
6\sqrt{\frac{pc}{2d}}b^3.
\]
With $s$ fixed, take $d$ large enough that the last two coefficients sum to less than one, uniformly over $c\le2C+3$. Since $a^3\le a^2$ and $a,b\le1$, the resulting bound is strictly less than one if $b>0$. All choices and constant decompositions are fixed once for the family, proving the claimed uniform polynomial dependence.
\end{proof}

\section{A polynomial-size global projective embedding}

Classical sufficiently ample embeddings give equations of degree two; see Mumford~\cite{Mumford} and the stronger determinantal presentation of Sidman and Smith~\cite{SidmanSmith}. The issue here is different: an input polynomial may have exponential degree and exponentially many monomials. Standard circuit homogenization and gate encodings (see, e.g., the arithmetic-complexity background in Bürgisser, Clausen and Shokrollahi~\cite{BCS}) do not themselves give this bound: simply adjoining affine circuit-gate variables gives a triangular affine presentation but need not control the projective boundary. We give a small homogeneous construction with inverse chart maps, rather than relying on saturation or a complete high-degree linear series.

\begin{theorem}[Global quadratic circuit embedding]\label{thm:scheme}
Let $B$ be a finitely generated $\Q$-algebra with named base coordinates $y_1,\ldots,y_b$. Let $X\subseteq\Pj_B^{n-1}$ be defined by division-free rational arithmetic circuits in $x,y$ whose outputs are homogeneous in $x$ over $B$; variables are explicitly listed. In deterministic polynomial time in the total joint circuit bit length one can write homogeneous relative quadrics in a single projective space over $B$ defining a scheme isomorphic to $X$ over $B$, with at most $O(S^4)$ coordinates for total joint input bit length $S$. Their coefficients are affine in the named base parameters. The embedding coordinates have polynomial-size arithmetic circuits, and the inverse is given on a standard open cover by ratios of coordinates. No degree bound, reducedness, or real point is required. The isomorphism persists under arbitrary base change of $B$, including nonreduced and rank-jumping fibers.
\end{theorem}
\begin{proof}
\emph{Equalizing degrees.} Use binary products and linear combinations. Assign projective variables, base leaves and constant leaves weight one (weights track only projective degree after homogenization). At each gate promote inputs of smaller weight to the largest input weight in a single promotion; a linear gate keeps this common weight and a product doubles it. All weights are powers of two, and their maximum $D$ has logarithm at most the circuit depth.

Make a copy for each variable $x_i$. In copy $i$, replace a rational constant $c$ with the linear gate $cx_i$ and a base leaf $y_k$ with the named linear gate $y_kx_i$; replace each promotion from weight $d$ to $d'\ge d$ by the gate $g=x_i^{d'-d}b$, where $b$ is its input. Include the repeated squares $p_{j,d}=x_j^d$ for every variable $j$ at each level, starting with $p_{j,1}=x_j$. Variables are shared across copies. The new gates are homogeneous of their weights. For a nonzero homogeneous output $f$ of degree $e$ and assigned weight $d$, its copy is $x_i^{d-e}f$: in the localization inverting $x_i$ it is $x_i^d f(x/x_i,y)$, and injectivity of multiplication by the formal $x_i$ in $B[x]$ gives the identity polynomially even over nonreduced $B$. The zero polynomial likewise remains zero. Imposing every copy gives exactly the original ideal sheaf, since the matching multiplier is a unit on each $x_i\ne0$ chart, with no need to compute $e$.

\emph{Coordinates.} For gates $a,b$ of weight $d$, put $K=D/d$. Introduce an anchor $A_a=a^K$ and the coordinates for ordered pairs
\[
 C_r(a,b)=a^{K-r}b^r,\qquad r=1,2,4,\ldots,K.
\]
Interpret $C_K(a,b)$ as $A_b$ and $C_r(a,a)$ as $A_a$. Retain only ordered pairs with a pivot as either entry, or pairs $(g,b)$ where $g$ is a linear gate with immediate input $b$; all coordinates have degree $D$. The coordinates $A_{x_j}=x_j^D$ have no common projective zero on the source. Treat the retained names as new homogeneous projective variables and, for $r<K$, impose
\begin{align}
 C_r(a,b)^2&=A_a C_{2r}(a,b),\label{eq:square}\\
 C_r(a,b) A_p&=C_r(a,p) C_r(p,b),\label{eq:bridge}\\
 C_r(a,p) A_p&=C_{2r}(a,p) C_r(p,a),\label{eq:reverse}
\end{align}
where $p$ ranges over the $p_{j,d}$ at that level. The first two identities are imposed on retained pairs, and the third on every gate and pivot. Set $A_{p_{j,d}}=A_{x_j}$. Constant leaves are represented by the named linear gates just described.

For a linear gate $g=\sum_b c_b b$ impose $C_1(a,g)=\sum_b c_b C_1(a,b)$ for first argument $a=g$ and every pivot at its level. For a product $g=ab$ of weight $2d$ impose
\[
 A_g^2=A_a A_b,\qquad
 A_{x_j} C_1(p_{j,2d},g)=C_1(p_{j,d},a) C_1(p_{j,d},b)
 \quad(1\le j\le n).
\]
For a promotion $g=x_i^{d'-d}b$ of weight $d'$, introduce supplementary pivot coordinates $P_{j,i;e}=x_j^{D-e}x_i^e$ for exponents $0,D$, powers of two up to $D$, differences of two such powers, and their complements in $D$. Identify $P_{j,i;0}=A_{x_j}$, $P_{j,i;D}=A_{x_i}$, $P_{j,i;1}=C_1(p_{j,1},x_i)$. Impose
\[
 A_g=C_{D/d'}(p_{i,d},b),\qquad A_{x_j} C_1(p_{j,d'},g)=C_1(p_{j,d},b)P_{j,i;d'-d}.
\]
For all supplementary exponents impose swapping $P_{j,i;e}=P_{i,j;D-e}$ and the bridge $P_{j,i;e}A_{x_k}=P_{j,k;e}P_{k,i;e}$. At $0<e<D$ impose
\[
P_{j,i;e}^2=\begin{cases}
 A_{x_j}P_{j,i;2e}& 2e<D,\\
 A_{x_j}A_{x_i}& 2e=D,\\
 A_{x_i} P_{j,i;2e-D}&2e>D.
\end{cases}
\]
The exponent list is closed under doubling modulo $D$. Also impose $A_{x_j}P_{j,i;e}=P_{j,i;u}P_{j,i;v}$ whenever the recursion $e=u+v$ is used: powers of two by doubling, positive differences $2^a-2^b$ by adding $2^{a-1}$ to $2^{a-1}-2^b$, and complements $D-(2^a-2^b)$ by adding $D-2^a$ to $2^b$. All factors belong to the same list.

For each copied output $g$ of weight $d$ impose $C_1(p_{j,d},g)=0$ for all $j$. Replace every linear equation by its products with all coordinates; this gives the same ideal on every projective chart. Every relation holds under the monomial substitution on $X$.

\emph{Coverage.} At a geometric point of the new scheme some anchor must survive: if all vanish, descending through~\eqref{eq:square} from $C_K(a,b)=A_b$ makes every coordinate vanish. If all base anchors vanish, each supplementary coordinate has zero square by the supplementary square identities; the promotion anchor then vanishes if its input anchor vanishes (descend through the dyadic square identities). A surviving product anchor forces both input anchors to survive. For a linear gate use first argument $g$. If all its input anchors vanish, descending through~\eqref{eq:square} gives $C_1(g,b)=0$ for each input, and the gate equation gives $A_g=C_1(g,g)=0$. Induction back to variable leaves shows some $A_{x_j}$ survives. This argument establishes the open cover, not an equality of scheme ideals by radicals.

\emph{Chart rings.} Normalize $A_{x_j}=1$. At each level take $p=p_{j,d}$, so $A_p=1$. The coordinates $C_1(p_{j,1},x_i)$ give the affine variables with $x_j=1$. The supplementary recursions compute $P_{j,i;e}$ from $P_{j,i;1}$ for the normalized pivot $j$; swap and bridge then compute all other supplementary coordinates. The linear, product and promotion equations compute $C_1(p,g)$ for every gate in circuit order. Equation~\eqref{eq:square} then computes $C_r(p,g)$ by squaring up to $A_g$. Starting at $C_K(g,p)=1$, equation~\eqref{eq:reverse} computes $C_r(g,p)$ downwards. Finally~\eqref{eq:bridge} computes every remaining retained coordinate, including the anchors by the preceding forward recursion. When $K=1$, the aliases already give all coordinates. These are identities in the chart ring; no root extraction is involved. The output equations recover exactly the original affine ideal by the copy $i=j$. Conversely the indicated monomial substitution satisfies every relation. The two ring maps are inverse on the displayed generators over $B$ and glue because they invert the single global morphism given by the degree-$D$ coordinates. This proves the relative scheme assertion, including nilpotents, over any base change.

There are $O(S^2)$ gates over all copies (including pivots), with at most one promotion per binary wire. The retained gate--pivot pairs number $O(S^3)$, each with $O(S)$ dyadic indices; the supplementary coordinates number $O(S^4)$ because the exponent list has $O(S^2)$ members. More precisely, $n$ variables, $G$ binary gates and $L=1+\log_2 D$ levels give $O(n^2(G+L)L+n^2L^2)=O(n^2(G+1)L)$. The equation lists and dense encodings are polynomial length. Coefficients are small integers, input rationals or named base leaves appearing affinely, and exponents are represented by repeated squaring. No large value of a base-only subcircuit is evaluated and no expanded degree-$D$ polynomial is required.
\end{proof}

For example the nonreduced projective scheme $x_1^{2^r}=0$ in $\Pj^1$ has chart ring $\Q[t]/(t^{2^r})$ at $x_0=1$. The construction retains this entire ring with polynomial size, whereas the associated best-approximation point locus has just one point. This is a scheme assertion without a saturated-ideal computation.

\paragraph{Sharper regimes.}
For fixed total binary circuit depth $b$, counting linear as well as product gates, the coordinate count is $O_b(n^2+nG)$. Each output depends on at most $2^b$ input leaves, and its explicit polynomial expansion has bounded size depending only on $b$ (over $\Q$, or over a named coefficient ring with bounded gate depth). Take $D=2^b$ and all pivot-pair monomials $P_{j,i;e}$ for $0\le e\le D$, with square, swap, bridge and successive-add-one relations as above. For each homogeneous output $f$ of degree $e$ with variable support $I_f$, introduce the degree-$D$ monomials on $I_f\cup\{j\}$ for each pivot $j$, identifying duplicates. Impose permutation equations and single-factor flattening minors of the corresponding ordered Veronese tensors. If all pure anchors vanish then every such tensor vanishes at a geometric point, since a nonzero symmetric product tensor has a nonzero diagonal coordinate. On chart $A_{x_k}=1$, the local Veronese relations express all degree-$D$ monomials on $I_f\cup\{k\}$ in first-change coordinates $x_k^{D-1}x_i$ by splitting off one changed index at a time. For a monomial $m$ on $I_f$ of degree $h\le D$ the bridges
\[
 (x_j^{D-h}m)A_{x_k}=(x_k^{D-h}m)P_{j,k;h}
\]
recover every other monomial on the chart. Impose the linear equations $x_j^{D-e}f=0$ (as quadrics by multiplication with all coordinates). These recover the original ideal sheaf on every chart by taking $j=k$, and the displayed monomial maps are inverse chart-ring maps. This proof gives the sharper fixed-depth bound for rational homogeneous output polynomials expanded at bounded depth; the general joint relative compiler above avoids deciding identities in an arbitrary presented coefficient ring.

\begin{theorem}[Quadratic size at bounded formal degree, arbitrary depth]\label{thm:weighted}
Fix $B$. Declare all leaves of a division-free rational circuit to have formal degree one, additions to take the maximum and products the sum. If formal degrees are at most $B$ and outputs are homogeneous, a deterministic polynomial-time global scheme compiler uses $O_B(n^2+nG)$ coordinates for $n$ listed variables and $G$ binary gates, preserving arbitrary base change. The conclusion also holds directly for positively graded homogeneous circuits of degree at most $B$ with rational scalar coefficients. Gate coordinates may be nonmonomial sections.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 6, p.~7 (label \texttt{thm:weighted}).\end{proof}

For the explicit hypersurface family in the next theorem, take only $P_{j,i;e}$ for dyadic exponents and their complements, plus $0,D=2^r$, identifying $P_{j,j;e}=A_{x_j}$ for every $e$. In addition to square, swap and bridge, compute the complementary exponents in descending order by
\[
 P_{k,i;D-2^a}A_{x_k}=P_{k,i;D-2^{a+1}}P_{k,i;2^a},\qquad 0\le a<r.
\]
On each anchor chart these determine every coordinate without roots; the single equation $A_{x_0}=2A_{x_1}$ recovers the original hypersurface on every chart. This uses $O(n^2r)$ coordinates, giving order $\Theta_n(r)$ at fixed $n\ge4$ by the lower bound below.

\begin{theorem}[Superlinear dimension obstruction]\label{thm:dimension}
Let $D=2^r$, $r\ge1$, $n\ge4$. The integral rational variety
$X=V(x_0^D-2x_1^D)\subseteq\Pj^{n-1}$ has real points and a circuit with $O(r)$ gates and $n$ listed variables. Every isomorphic projective scheme cut out by quadrics in $\Pj^{M-1}$ satisfies
\[
M\ge1+(n-1)r.
\]
The same bound holds for the nonreduced scheme $V(x_1^D)$. A realization as a linear section of the Segre embedding of $\Pj^{k-1}\times\Pj^{k-1}$ requires $k\ge1+(n-1)r/2$.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 7, p.~9 (label \texttt{thm:dimension}).\end{proof}
For $n$ proportional to $r$, the lower bound is quadratic in gate-and-variable count and superlinear even in the explicit bit encoding of length $O((n+r)\log(n+r))$. It is a scheme-size obstruction, not a point-topology obstruction.

\begin{theorem}[Sharp monomial coordinate law]\label{thm:monomial}
For $D=2^r$, $r\ge2$, $n\ge4$, any closed embedding of $V(x_1^D)\subset\Pj^{n-1}$ by monomial sections of $\mathcal O(d)$ whose image is cut out scheme-theoretically by quadrics requires at least
\[
 (n-1)+\binom{n-1}{2}(r-1)
\]
coordinates. For $V(x_0^D-2x_1^D)$ the bound is $(n-2)+\binom{n-2}{2}(r-1)$. The optimal monomial coordinate count is consequently $\Theta(n^2r)$ for both families, jointly in $n,r$. The first bound also applies to any torus-invariant linear system on the thickened hyperplane.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 8, p.~9 (label \texttt{thm:monomial}).\end{proof}

\section{From global equations to symmetric tensors}
For the absolute case take $B=\Q$ in Theorem~\ref{thm:scheme}; ordinary full Veronese re-embedding is also sufficient when size is not at issue. Pad the presentations to common $\Pj^{m_0-1}$ by forced zero coordinates, multiplying linear constraints by all coordinates as above.
Write their quadrics $x^\top H_jx=0$ with rational symmetric $H_j$, and let $L$ be the subspace of symmetric matrices orthogonal to all $H_j$. Nonzero products in $L$ are exactly lines $[xx^\top]$ with $[x]$ on the variety: symmetry makes the two factors proportional. The description also holds in the incidence scheme, including nonreduced input: on a product chart with a common pivot normalized to one, symmetry equates the two factors coordinate by coordinate. These charts cover by the geometric-point description. The remaining equations are precisely the quadrics. This auxiliary scheme statement does not assert algebraic universality of actual complex maximizing directions.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:completion} with $H=L$ and divide the completed tensor by $h$. Its squared norm is $Nc/h^2=1+h^{-2}$. Lemmas~\ref{lem:coll} and~\ref{lem:trace} give complex spectral norm $1/h$, attained over the reals because the variety has a real point. On a unit product line spanned by $p$, the nearest array is $p(p^*T)$ at squared error $\|T\|_F^2-|p^*T|^2$. Thus the exact optimum is one.

For unit $x$ in the quadratic presentation, put $v=x\otimes x$. Vectorize and zero-pad the projector $vv^*$ as a tensor factor. The complete optimizer map is
\begin{equation}\label{eq:map}
[x]\longmapsto X_x=h^{-1}(vv^*)^{\otimes3}.
\end{equation}
Indeed the maximizing directions are just the collinear triples in Lemma~\ref{lem:trace}; their common phases cancel from orthogonal projection onto the product line. The cubic value on the Hermitian projector is one, and conjugation gives the same description for the Hermitian contraction with the real tensor. Trace two core factors of $hX_x$ to recover $vv^*$. A nonzero column recovers $[v]$, and reshaping and reading another nonzero column recovers $[x]$. These give semialgebraic inverse charts. Continuity on the compact projective locus proves the homeomorphism, compatible with conjugation. For nonunit representatives use $vv^*/(v^*v)$, so for $K\subseteq\R$ both directions are field operations. A real complex optimizer is a real rank-one array (recover real factors by a nonzero entry), hence a real optimizer by equality of the two errors. Composing with the inverse projective charts finishes the assertion.
\end{proof}

\begin{corollary}[Deterministic polynomial-bit construction]\label{cor:effective}
Under the circuit hypothesis of Theorem~\ref{thm:scheme}, the fully symmetric tensors can be constructed deterministically in polynomial bit time, including dense array output, at rational base parameters. The common rational family below has polynomial shared arithmetic-circuit encoding size. The real-point promise in Theorem~\ref{thm:main} ensures unit optimum.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:completion} one may take $C=m^3+2$, because every uncompressed trace-cubic tensor entry has modulus at most one. Use padded banks $J=p=3s^2$ with odd $s$, and take $d=1000p(2C+3)$. The strict norm estimate follows directly. Replace each four-square step for a positive rational $a/b$ by expanding the integer $ab$ in binary, representing odd powers of two by two equal squares, then dividing the roots by $b$. Rational LDL elimination has polynomial bit length by the minor formulas for pivots and triangular factors. The required numbers of terms before padding are polynomial in $m$ and $\log p$: the factored constant matrices have order at most $m^2$ and there are only a fixed number of square-decomposition layers. All scale parameters, including $h$ and $c$, have bit length polynomial in these quantities. Starting with $s=1$, triple $s$ until both banks suffice, padding zeros. Success occurs at polynomial $p$, since the required counts are polynomial in $m$ and $\log p$. This is a deterministic effective version of the same polynomial-in-$D$ expressions, not a parameter-dependent factorization.

The same minor bounds for the subspace projectors and fixed number of matrix operations give polynomial dimensions, coefficient lengths, and bit time for absolute inputs. The relative family construction below maintains these bounds even if coefficient circuits would otherwise produce huge values.
\end{proof}

\section{Identical spectra in a global relative family}
\begin{theorem}\label{thm:family}
For the relative circuit presentation of Theorem~\ref{thm:scheme}, there is a fixed-format fully symmetric tensor $T(y,s)$ with polynomial-size shared rational arithmetic-circuit encoding and no real poles in the base parameters $y$ or extra parameter $s$. Deterministic dense rational evaluation is polynomial in the joint input and rational parameter bit lengths. All three Gram matrices are fixed for all real parameters, without a constant-rank or flatness hypothesis on the source family.

At a real base point $y$ of $\operatorname{Spec}B$ and $s\ne0$ its squared rank-one optimum equals one in $\F=\R,\C$ exactly when $X_y(\F)$ is nonempty; otherwise the optimum is strictly greater than one. The target-loss-one optimizer locus is semialgebraically homeomorphic to the corresponding point locus, with the real subfield correspondence when the parameter coefficients belong to that subfield. At $s=0$ all tensors agree, and their optimizer space is $\Pj^{m_0-1}(\F)\times\Pj^{m_0-1}(\F)$. Away from zero the distance law in the chosen quadratic presentation is
\[
\|X_x-X_z\|_F^2=\frac{2}{h^2}(1-|x^*z|^{12})
=\frac{2}{h^2}(1-|\iota(x)^*\iota(z)|^4),\qquad \iota(x)=x^{\otimes3}.
\]
In particular any finite list from Theorem~\ref{thm:main} admits such common-limit families.
\end{theorem}
\begin{proof}
Use the quadratic presentation coordinates $m_0$, and let $A(y):\operatorname{Mat}_{m_0}\to\R^a$ record all symmetry and quadric linear tests on a matrix $Z$, with rational affine coefficients in $y$ as above. The subspace $L_y=\ker A(y)$ can jump in dimension; instead of its projector use the constant-rank graph
\[
G(y,s):Z\mapsto\diag(Z,s J(A(y)Z)),\qquad
J(v)=\begin{pmatrix}0&v^\top\\-v&0\end{pmatrix}.
\]
The leading block is a left inverse, so this is a free relative graph space over $B[s]$. For $s\ne0$, rank additivity forces a nonzero graph product to have zero skew block. On product charts a pivot in the leading block and the zero cross blocks force both outside factor coordinates to vanish in coordinate rings; the remaining equations are exactly $A(y)Z=0$ because $s$ is invertible and $J$ injective. Symmetry gives the source scheme as before. This is a relative incidence isomorphism including nilpotents, not just a description of geometric points. At $s=0$ the common graph is the full leading matrix block and its products give the Segre variety.

For all real parameters,
\[
G(y,s)^\top G(y,s)=I+2s^2 A(y)^\top A(y)\succ0.
\]
Hence its orthogonal projector $P_G=G(G^\top G)^{-1}G^\top$ has no real poles, even at kernel-rank jumps. Fixed-order rational elimination is valid because all leading principal minors are positive. Its shared circuit description is polynomial, and rational specialization uses polynomial bits by determinant bounds; importantly only the affine residual coefficients are evaluated, never high-degree base-only coefficient circuits. For example a source coefficient $y^{2^r}$ can be represented by $r$ squarings and need not be printed even at $y=2$. Complex parameter pole-freeness is not claimed.

Use this graph range as $H$ in Lemmas~\ref{lem:trace}--\ref{lem:completion}, with $k=m_0+a+1$ fixed. The constant square decompositions of Corollary~\ref{cor:effective} are polynomial in the compression projector and chosen once for all parameters. The resulting tensor has fixed Gram matrices. The trace detector, completion strictness and collinearity show that spectral norm $1/h$ occurs in the specified field iff its projective fiber has a point (in the real case recover a real product line from a real projector). Otherwise compactness of unit triples gives strictly smaller attained norm. Target-level maps and metric formula are exactly~\eqref{eq:map}, with graph leading-block zero extension. The Gram and common tensor at $s=0$ are independent of $y$. The inner product of two unit projector factors is $|x^*z|^4$, so cubing gives the displayed identity. For a finite list, pad quadratic presentations and residual spaces to equal dimensions and apply the same completion with fixed constants.

In the original quadratic presentation, the smooth induced metric is $12/h^2$ times the projective metric normalized by distance $\arccos|x^*z|$. In the $\iota$ presentation the multiplier is $4/h^2$. These follow by expanding $1-\cos^{12}\theta$ and $1-\cos^4\theta$ near zero.
\end{proof}

\paragraph{A size obstruction for a prescribed embedding.}
For $D=2^r$, the curve $X_0^{D-1}X_2=X_1^D$ has a circuit of size $O(r)$ by repeated squaring (one can form the $(D-1)$st power as a product of successive squared powers). In its complete degree-$D$ Veronese presentation, $D+1$ real points $[1:t:t^D]$ with distinct $t$ give linearly independent normalized vectors, by the Vandermonde coordinates $1,t,\ldots,t^D$. Their twelfth tensor powers remain independent, by applying the twelfth powers of dual linear functionals. Thus those powers are affinely independent, and the distance law in Theorem~\ref{thm:family} determines their centered Gram matrix. Any Euclidean realization of that prescribed metric has affine dimension at least $D$; in particular $N^3\ge D$. Theorem~\ref{thm:scheme} instead chooses a small embedding.

\section{Actual stationary equations on a canonical projector stratum}\label{sec:critical}

Tensor eigenschemes and critical rank-one configurations have been studied extensively; see Beorchia, Galuppi and Venturello~\cite{BGV} and Draisma, Ottaviani and Tocino~\cite{DOT}. Here we complexify the real Hermitian loss equations, retaining independent conjugate coordinates and a canonical projector stratum. This is not a claim of arbitrary full tensor eigenschemes.

Fix a rational tensor of the construction with nonempty real fiber, and write $S$ for the completed symmetric trilinear form before division by $h$. In this section $X$ denotes the embedded projective scheme and $H$ its product-incidence matrix subspace (including zero extensions in the graph construction). We now relate the actual stationary equations to the source scheme. In the complexification of the real factor coordinates write $y,y'$ for independent conjugate copies. On the canonical trace-projector stratum impose zero added coordinates, $y=\operatorname{vec}Y$, $y'=\operatorname{vec}Y^\top$, $\tr Y=1$, and all rank-one minors of $Y$ and $\Gamma Y$ equal to zero. These stratum restrictions do not involve $H$. Let $\mathcal C$ on this stratum be defined by the actual normalized stationary equations
\begin{equation}\label{eq:station}
 S(y,y,\cdot)=y',\qquad S(y',y',\cdot)=y.
\end{equation}
Indeed $y^\top y'=\tr Y^2=1$ follows scheme-theoretically from trace-one rank-one minors. These equations have normalized value one and describe the actual best arrays on the Hermitian real form; every best line has its phase uniquely removed by trace one.

\begin{theorem}[Paired critical scheme]\label{thm:crit}
Over $\Q$, the split scheme $\mathcal C$ is isomorphic to
\[
\{([x],[z])\in X\times_\Q X:x^\top z\ne0\}.
\]
The map is $Y=vw^\top/(w^\top v)$, $v=x\otimes x$, $w=z\otimes z$ (with the same zero extensions). Its inverse is given by pivot charts. The Hermitian realification has the factor-exchanging conjugation involution, i.e. the corresponding open part of the restriction of scalars over $\Q(i)$; its real points are the conjugate pairs $([x],[\bar x])$. The assertion preserves nilpotents, on the stated stratum.
\end{theorem}
\begin{proof}
At zero added coordinates the first derivative of every completion term involving added variables is zero. The core gradient of $g_H$ belongs to $\operatorname{im}D$ by the chain rule. Thus~\eqref{eq:station} implies $D(Y^\top)=Y^\top$, hence $D(Y)=Y$, since $D$ commutes with transpose. This support condition is derived from the actual stationary equations, not imposed.

On an invertible-entry chart the rank-one minors give $Y=vw^\top$ exactly over the coordinate ring, with one pivot entry of $v$ normalized to one, the corresponding pivot of $w$ equal to the invertible matrix entry, and $w^\top v=1$. The support equation implies $P_Hv=v$, $P_Hw=w$ by extracting their pivot columns and rows. If $V,W$ are the reshapes of $v,w$, then $\Gamma Y$ identifies with $V\otimes W^\top$ up to permutation. Its rank-one minors force rank-one minors of each reshape: multiplying a minor of either by the square of an invertible entry of the other gives a Kronecker minor. By the product-incidence chart argument, the symmetric reshapes in $H$ identify with projective points of $X$ over the chart rings. Their pairing is invertible by trace one. Conversely, for a pair in the open product, the displayed $Y$ and $\Gamma Y$ both have trace one and rank-one minors, hence are idempotent; $D(Y)=Y$. For a variation $E$,
\[
d g_H(Y)[E]=\tfrac32\bigl[\tr(Y^2 D E)+\tr((\Gamma Y)^2\Gamma D E)\bigr]=3\tr(YE).
\]
Here partial transpose is self-transpose for the bilinear trace pairing. This gives~\eqref{eq:station}, and likewise for $Y^\top$. The chart maps are inverse and glue, proving exact scheme equality. After multiplication by $h$, tracing two core factors of the actual array $h^{-1}y^{\otimes3}$ recovers $Y$.
\end{proof}

\paragraph{A necessary limitation.}
One cannot generally remove the stratum and identify the entire unconstrained loss-critical/value scheme with this paired scheme. For the projective double point, the paired local complex ring is $\C[s,t]/(s^2,t^2)$ of length four and tangent dimension two. At any real rank-one optimum, a full local loss-critical/value ideal of that tangent dimension would require Hessian nullity two. Analytic splitting removes the positive regular directions, leaving a nonnegative real analytic germ in two real variables with no constant, linear, quadratic or cubic term (a nonzero odd leading form cannot be nonnegative). The gradient/value ideal thus lies in the cube of the maximal ideal, whose quotient has length at least six. This contradicts length four. The gradient/value ideal transforms by the chain rule, so analytic changes of coordinates do not remove the obstruction.

\section{Actual Hessian and the full local scheme at smooth points}\label{sec:hessian}
\begin{theorem}\label{thm:hess}
At each optimizer associated to $x\in X(\F)$, the Hessian nullity of the full Frobenius loss on the smooth nonzero rank-one array manifold is $\dim_\R T_xX$ for real optimization, and $2\dim_\C T_xX$ for complex optimization, including nonreduced source tangent directions. At a smooth source point the loss is real analytically Morse--Bott. There the full local complexified stationary/value scheme agrees with the canonical scheme of Theorem~\ref{thm:crit} (the single source copy in real-array complexification).
\end{theorem}
\begin{proof}
Write $W=vv^*$ for the trace-one Hermitian product projector at the optimizer. In a unit core projective chart put $Y=\sqrt{1-\|E\|^2}W+E$, with $E$ Frobenius-orthogonal to $W$ in the complex sense (real in the real case). Decompose $E=E_H+E_A$ into Hermitian and anti-Hermitian parts. Choose unitary product bases with $v=e_0\otimes e_0$ (conjugate the second basis for $\Gamma$). Let $P$ be the coordinate projection onto off-pivot row and column entries of $W$, and $P'$ the corresponding projection for $\Gamma W$ conjugated by $\Gamma$. Both are coordinate masks and commute. Their intersected Hermitian range $\tau$ is the real tangent to Hermitian product projectors: an off-pivot multi-index survives both masks iff only one product factor changes.

For $g_0(Y)=\tfrac12[\tr Y^3+\tr((\Gamma Y)^3)]$, the quadratic term of $1-|g_0(Y)|^2$ is
\[
Q(E)=3\|E\|^2-\tfrac32
\bigl(\|PE_H\|^2+\|P'E_H\|^2-\|PE_A\|^2-\|P'E_A\|^2\bigr).
\]
This follows by expanding the trace cubic and using $WEW=0$ and $\operatorname{Re}\tr(WE^2)=(\|PE_H\|^2-\|PE_A\|^2)/2$, and similarly after partial transpose. The kernel is exactly $\tau$. Since $DW=W$, the corresponding quadratic term for the compressed cubic is
\[
3\|(I-D)E\|^2+Q(DE),
\]
by homogeneity and $\|DY\|^2=1-\|(I-D)E\|^2$. Its kernel is $\tau\cap\operatorname{im}D$. This is the tangent of the product-projector scheme intersected with the support conditions; the exact scheme charts of Theorem~\ref{thm:crit} identify it with the indicated source tangent, even at nonreduced points. The added-coordinate bound in Lemma~\ref{lem:completion} gives a positive definite added-direction Hessian, and no mixed core/added Hessian term occurs.

For unrestricted factor triples, use affine factor-line charts with common coordinate and three differences $e_i$ summing to zero. Symmetry makes first differences vanish identically along the diagonal. At a unit maximizing factor $z_0$, the inherited complex spectral bound implies $|S(z_0,e,e)|\le1/2$ for unit $e\perp z_0$: otherwise phase-rotate $e$ and expand the normalized diagonal cubic at $z_0+t e$ to second order (its linear term vanishes by Cauchy equality); the coefficient exceeds $3/2$ normalization, contradicting complex norm one. Thus the real part of the second trilinear change along differences is
\[
-\tfrac12\sum_i\|e_i\|^2-\tfrac12\operatorname{Re}\sum_i S(z_0,e_i,e_i)
\le-\tfrac14\sum_i\|e_i\|^2.
\]
All difference directions therefore have definite positive loss Hessian. The remaining scalar coordinate of an actual rank-one array contributes positive squares by orthogonal least squares. These are genuine array charts, not redundant factor gauges. Scaling by $h$ leaves kernels unchanged.

At a smooth $x$ the optimizer manifold is real analytic from the inverse charts and has the same dimension as this kernel. Loss is constant there, so the analytic parameter Morse lemma makes the transverse loss regular squares and no tangential function. The full local complexified gradient/value ideal is accordingly smooth reduced. On the canonical paired scheme the map to actual array copies $h^{-1}y^{\otimes3},h^{-1}(y')^{\otimes3}$ satisfies all raw stationary/value equations scheme-theoretically by~\eqref{eq:station} and $y^\top y'=1$: contracting the raw residual with the other two factors gives zero in each slot. It is a local closed immersion because trace recovery gives its inverse, and the defining tensor-power and recovered-projector equations cut out its image. At a smooth point this immersion is between smooth local schemes of the same dimension, hence an isomorphism (a nonzero ideal in the regular local target domain would reduce dimension). The real-array case uses the symmetric diagonal copy. No assertion extends this full local scheme identification to arbitrary singular source points.
\end{proof}

\section{Local residual ideals and functoriality}
\begin{theorem}[Local residual-ideal realization]\label{thm:resid}
At every optimizer of the universal symmetric tensor, the full ordinary rank-one loss excess has an exact real-analytic sum-of-squares representation, with an analytic residual ideal whose quotient is the local analytic ring of the source scheme in the real case, or its Hermitian conjugate-paired realification in the complex case. In complexified local analytic coordinates the latter is the open $X\times X$ scheme of Theorem~\ref{thm:crit} at the corresponding conjugate pair. All additional regular directions are residual coordinates. The assertion includes nonreduced germs and refers to this explicit residual ideal, not to the raw gradient/value ideal or to uniqueness among all possible sum-of-squares representations.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 13, p.~15 (label \texttt{thm:resid}).\hfill$\square$

The residual-ideal statement is stronger than recovering the reduced zero set: the companion uses an analytic sum-of-squares representation in a genuine array chart, not the raw gradient ideal, whose nonreduced restrictions are addressed there.

The construction also implements rational projective morphisms $f:X\to Y$ presented by division-free homogeneous circuit coordinate functions of one common degree, without a common zero on $X$ and with image in $Y$, with both source and target having the above circuit presentations. Target-loss-one loci are used for empty fields. The full circuit-selector proof and positive normalized density-factor construction appear in the Proof Companion, Lemma 14 and Theorem 15, pp.~16--19. The nonexpansive version gives a literal projective-scheme morphism on canonical paired charts; this is distinct from the larger-star and finite-category point-locus construction.
\begin{theorem}[Linear, metric-nonexpansive realization of a morphism]\label{thm:funct}
For one such projective morphism, the source and target can be embedded in polynomial size and realized by same-format perfectly flat symmetric tensors with the same $h$. A fixed rational linear map on arrays sends every actual source optimizer to its corresponding target optimizer, without any normalization. It is nonexpansive on these optimizer point loci for their Frobenius chord metric and intrinsic path lengths. On the canonical paired critical schemes the same map gives the product morphism on the entire source stratum (no additional target-pairing-open restriction). The construction holds over the relative base as above; polynomial size for a star by this particular construction requires a fixed number of arrows.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 15, p.~17 (label \texttt{thm:funct}).\hfill$\square$

\begin{theorem}[An exponential star obstruction]\label{thm:star}
Suppose $m$ morphisms from a projective scheme to $\Pj^1$ are jointly surjective onto $(\Pj^1)^m$ on complex points. For arbitrary projective embeddings and optimizer realizations of the type above with common $h$, if every one of the induced maps is nonexpansive in the actual optimizer chord metric, the source embedding requires at least $2^m$ coordinates. The same lower bound holds if instead the maps of normalized density factors are positive trace-preserving linear maps (without a common-$h$ requirement).
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 16, p.~19 (label \texttt{thm:star}).\hfill$\square$

\begin{theorem}[Exact linear stars and finite categories]\label{thm:category}
A source projective variety and $m$ projective morphisms to rational projective varieties, all with real points, given by homogeneous circuits and the compatible chart tuples in the Proof Companion, Theorem 17, p.~19 (pointwise compatibility suffices), admit a deterministic polynomial-size realization by rational fully symmetric perfectly flat tensors with common $N,h$, exact squared optimum one over both fields and the same point-locus, real-subfield and conjugation guarantees as Theorem~\ref{thm:main}. Every star arrow is represented by a fixed rational linear map of actual optimizer arrays with no point-dependent normalization. Its underlying positive trace-nonincreasing density-factor map has exactly constant success $1/C_s$, $m+1\le C_s<m+2$, and the optimizer map is $\sqrt{C_s}$-Lipschitz in the chord and intrinsic path metrics.

For any finite category of such varieties and actual morphisms, with the entire arrow list, composition table and circuits for all arrows explicitly supplied, there is also a polynomial-size realization of every arrow by rational linear maps with strict composition and identities on the native core matrix and core array spaces. The accompanying metric bounds are given in the same companion theorem. This assertion does not demand ambient nonexpansion or identify canonical holomorphic paired critical schemes.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 17, p.~19 (label \texttt{thm:category}).\hfill$\square$

\section{Filtered flat completion and local robustness}
\begin{lemma}[Scalar projection]\label{lem:scalar}
For any tensor $T$ and absolute squared error threshold $u<\|T\|_F^2$, the rank-at-most-one array sublevel strongly deformation retracts onto its nearest-on-each-line arrays, parametrized by unit product lines $[p]$ with $|p^*T|^2\ge\|T\|_F^2-u$. These retractions are compatible with every such threshold.
\end{lemma}
\begin{proof}
Zero is excluded. The product line of a nonzero rank-one array is continuously recovered by unfolding pivot charts. On each line the nearest point is $p(p^*T)$ and admissible scalars form a disk or interval centered there. Straight contraction to its center decreases loss, remains nonzero and fixes the center, independently of the unit representative. Recovering the line gives the asserted homeomorphism.
\end{proof}

\begin{theorem}[Filtered completion]\label{thm:filtered}
Let $S$ be any rational real symmetric trilinear form of complex spectral norm at most one. For every $0<\tau<1$ it has a scalar-Gram flat completion $G$ whose product-line amplitude superlevels $|G|\ge\alpha$, $\alpha\ge\tau$, simultaneously strongly deformation retract to the corresponding core superlevels $|S|\ge\alpha$, fixing the core. This holds over either field and uniformly for the projector-compressed families. Absolute rank-one squared-error thresholds correspond by Lemma~\ref{lem:scalar}: $\|S\|_F^2-\alpha^2$ and $(\|G\|_F^2-\alpha^2)/h^2$. The format is polynomial in the core input size and $\tau^{-1}$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:completion} also works for this fixed arbitrary core, using its unfolding with $D=I$. Its mixed trilinear term, with one core argument and two auxiliary arguments of unit norm, has norm at most $\sqrt c/L$: for a fixed core argument its auxiliary matrix has disjoint two-coordinate blocks with entries $q_\ell^\top x/L$. The pure auxiliary spectral norm is at most $6\sqrt{pc/(2d)}$ by the diagonal estimate and Lemma~\ref{lem:coll}. Choose $d$ so both bounds are at most $\epsilon$ as specified below.

For unit triple factors $z_i=a_i x_i+b_i y_i$ with orthogonal core/auxiliary parts and $a_i,b_i\ge0$, a contraction of modulus at least $\tau$ implies $a_1a_2a_3\ge\tau-4\epsilon$ by the four auxiliary expansion terms. For $\epsilon<\tau/8$ each $a_i\ge\tau/2$. Put $r_i=b_i/a_i\le R=2/\tau$, $K=\sum_i r_i^2$. Shrink all auxiliary parts by common $\lambda$ from one to zero, renormalizing. The amplitude is
\[
\frac{|N(\lambda)|}{\prod_i(1+\lambda^2r_i^2)^{1/2}},
\qquad N(\lambda)=s+\lambda^2m+\lambda^3a,
\]
where $s=S(x_1,x_2,x_3)$, $|m|\le\epsilon K$, $|a|\le\epsilon RK/3$. These inequalities follow by bounding pair products by half the sum of squares and each triple product by $R$ times the associated pair. Since $|N(1)|\ge\tau$ and $K\le3R^2$, for sufficiently small $\epsilon$ one has $|N(\lambda)|\ge\tau/2$ throughout. The derivative of the logarithm of amplitude is at most
\[
\frac{|N'(\lambda)|}{|N(\lambda)|}
-\sum_i\frac{\lambda r_i^2}{1+\lambda^2r_i^2}
\le \lambda K\left(\frac{2(2+R)\epsilon}{\tau}-\frac{1}{1+R^2}\right)\le0
\]
after choosing $\epsilon$ smaller still. Thus shrinking increases amplitude, independently of phases, continuously even when an auxiliary part is zero. It fixes the core and works for all thresholds simultaneously. The required $\epsilon^{-1}$ is polynomial in $\tau^{-1}$, hence the prescribed completion sizes are polynomial by Corollary~\ref{cor:effective}.
\end{proof}

\begin{theorem}[Robustness and its ceiling]\label{thm:robust}
For a tensor $T$ of nonzero spectral norm $\sigma$ over the chosen field, some $\delta_0>0$ permits simultaneous strong deformation retractions of all rank-one error sublevels with slack $0\le\delta\le\delta_0$ onto the optimizer set. For $\delta\ge\sigma^2$ the sublevel is star-shaped. If the three unfolding spectra are perfectly flat, the format is $N^3$, $N>1$, and the minimum squared error is one, then $\sigma^2\le1/(N-1)$, sharply for rational examples.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:scalar} to the sublevels of the profiled function $f=\sigma^2-|p^*T|^2$ on the compact product of projective spaces. A semialgebraic triangulation of this real-valued function (allowing monotone reparametrization of its range) makes it piecewise linear; see~\cite{BenedettiShiota}. Below the least positive vertex value every point has positive barycentric mass on zero vertices. Keep and renormalize that mass, interpolating straight within each simplex; this decreases the profiled function and agrees on faces, fixing minima. The resulting simultaneous retractions extend to arrays by scalar projection.

If $\delta\ge\sigma^2$, zero lies in the sublevel and all segments to zero remain there by convexity of squared distance and rank preservation. In a flat tensor $\sigma^2\le\|T\|_F^2/N=(1+\sigma^2)/N$ by any unfolding norm. The diagonal tensor of size $N=k^2+1$ with all $N$ nonzero diagonal entries $1/k$ has squared spectral norm $1/k^2$, Gram $k^{-2}I$, and unit error, attaining the ceiling.
\end{proof}

\section{Exact global conormal extension on projective products}
\begin{lemma}[Cubic conormal extension]\label{lem:globalconormal}
Let $Z$ be the affine cone of a Segre--Veronese embedding in independent vector blocks, of positive block degrees $d_j$. Every homogeneous quadratic polynomial covector field annihilating the cone tangent away from its vertex is the restriction of the differential of a cubic in the ideal of $Z$. Rational data admit a rational cubic.
\end{lemma}
\begin{proof}
Eliminate duplicate ordered coordinates: multiply the linear equation identifying a duplicate coordinate by its quadratic covector component to correct that component on the cone, subtracting its contribution from the identified original. It suffices to use distinct monomial coordinates $X_a=x^a$, with $|a_j|=d_j$. Split the covector according to total multidegree $\alpha$: its component at $X_a$ restricts to $c_a x^{\alpha-a}$ with $a\le\alpha$, $|\alpha_j|=3d_j$. Tangent annihilation on the parametrizing torus is exactly $\sum_a c_a a=0$. Differentials of binomial cubics with two triple decompositions of $\alpha$ give differences of the occurrence-count vectors of those triples. We show these span the kernel just displayed.

Label the $3d_j$ tokens in block $j$ with multiplicities specified by $\alpha_j$. A function of $a$ orthogonal to those differences lifts, forgetting token labels, to a function $g$ of tuples of $d_j$-subsets whose sums over every simultaneous partition into three tuples are constant. In a fixed block exchange two disjoint subsets $A,B$ between two members of a partition. It follows that $g(A,U)-g(B,U)$ agrees for disjoint tuples $U$ of the other blocks, because the third partition tuple stays fixed. The disjointness graph is connected: any two such tuples have a common disjoint tuple in the residual tokens. The same holds in the fixed block, so telescoping extends independence to arbitrary $A,B$. Repeating across blocks expresses $g$ as a sum of functions on individual block subsets, with each having constant sum on three-way partitions.

In one block, exchange tokens $i,k$ between disjoint $(d-1)$-subsets $R,S$ avoiding them. The difference $g_j(R\cup\{i\})-g_j(R\cup\{k\})$ is independent of $R$ by connectedness of the disjointness graph on these subsets (now $3d-2$ tokens; the case $d=1$ is immediate). Choose one subset avoiding any three designated tokens to see the additive cocycle identity of these differences. They are therefore differences of fixed token weights. Single-token exchanges connect all $d$-subsets, so the function is the sum of the weights plus constant. Invariance under exchanges of identically labeled tokens makes their weights equal, and the constant is absorbed in the weights. Hence the original $g(a)$ is linear in $a$; conversely such linear functions have constant triple-partition sums. Orthogonal complements prove the kernel statement including repeated factors in cubic monomials. Rational linear solves and the duplicate-coordinate corrections give the asserted rational cubic.
\end{proof}

\begin{theorem}[Every projector polynomial on a projective product]\label{thm:prodpoly}
Let $p$ be a real-valued polynomial with real rational coefficients in entries of the normalized projectors on a product $\mathcal M_\F=\prod_j\Pj^{m_j-1}(\F)$. Suppose $p\ge0$ on $\mathcal M_\C$ with a real zero. There is a fully symmetric rational perfectly flat tensor of exact squared optimum one over both fields, with simultaneous compatible sublevel retractions to the exact respective $p$ sublevels at
\[
 \eta(u)=1+(2\epsilon u-\epsilon^2u^2)/h^2
\]
for every $u$ of any prescribed bounded interval containing the range of $p$, with positive rational $\epsilon$ and positive integer $h$ chosen so this map increases strictly. No nondegeneracy of critical levels is assumed.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 42, p.~45 (label \texttt{thm:prodpoly}).\end{proof}

\begin{corollary}[Tensor-free positive-amplitude criterion]\label{cor:polycriterion}
A pair of real and complex diagrams admits common continuous strictly increasing threshold realization by a rational fully symmetric perfectly flat unit-minimum tensor, in a bounded window uniformly below the zero-array error, if and only if it admits common continuous strictly increasing natural sublevel equivalence to a rational projector polynomial as in Theorem~\ref{thm:prodpoly}, in a bounded value window. The same equivalence holds for continuous nondecreasing reindexings.
\end{corollary}
\begin{proof}
Sufficiency is the theorem in a bounded interval enlarged to contain the polynomial range. Conversely, for such a rational tensor the squared spectral norm $\sigma^2=\|T\|_F^2-1$ is rational. On the product of its factor projective spaces $p=\sigma^2-|T(a,b,c)|^2$ (unit factors) is rational projector-polynomial by expanding the squared modulus. It is nonnegative and vanishes at a real maximizing triple. Below the zero-array threshold, simultaneous scalar retraction identifies actual error $e$ with $p\le e-1$. Subtract one from the source map. This equivalence neither provides an effective classifier nor covers cone-tip transitions.
\end{proof}

\begin{theorem}[Undecidability at a single closed birth]\label{thm:undecbirth}
For a nonempty connected finite simplicial complex $K$ of zero reduced mod-two homology, its constant-zero closed sublevel diagram is continuously realizable by a real tensor under nondecreasing threshold reindex if and only if $K$ is contractible. In the affirmative case a bounded continuous strictly increasing reindex into one rational fully symmetric perfectly flat unit-minimum tensor works over both fields. Consequently continuous realizability is undecidable even for rational compact polyhedra of dimension at most four under this connected mod-two-acyclic promise.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:contob}, the first nonempty stage must equal the exact optimum. Its compact real algebraic set, if homotopy equivalent to $K$, is connected mod-two acyclic, hence zero-dimensional by Sullivan's even-link theorem and therefore a singleton. Conversely constant map of a contractible $K$ to a point gives a natural equivalence and the single-component birth in Corollary~36 of the Proof Companion (p.~41) realizes it over both fields. Novikov's undecidability of contractibility, in the dimension-four version discussed in Tancer~\cite[Appendix A]{Tancer}, applies. Connectedness and mod-two acyclicity are decidable by finite simplicial boundary computations; an algorithm under this promise would decide all nonempty dimension-at-most-four complexes by rejecting those failing the promise and applying it to the others. That contradicts Novikov. This is effective-classification impossibility, not a restriction on target dimension or a negative claim about particular valid realizations.
\end{proof}

\section{Exact affine numerical universality with full symmetry}
The nonlinear threshold in Theorem~\ref{thm:prodpoly} can be replaced by an exactly affine law. The device is a rational linear lift with a variable squared norm, together with the cubic conormal correction.

\begin{theorem}[Exact affine squared-loss landscape]\label{thm:affine}
Under the hypotheses of Theorem~\ref{thm:prodpoly}, there is a fully symmetric rational cubic tensor with identical scalar full-rank row Gram matrices in all three modes and squared optimum one over both fields, such that its actual rank-at-most-one error sublevels at
\[
 E(u)=1+a u\qquad(a>0\text{ rational})
\]
simultaneously and conjugation-compatibly strongly deformation retract onto the respective exact $p$ sublevels for every $u$ in a prescribed bounded interval containing the range of $p$. Its optimizer sets are precisely the embedded zero loci; rational real zeros give rational arrays. For an explicit rational Hermitian biquadratic on two projective factors the construction has polynomial format overhead in the matrix input dimension (the bit cost is proved in Corollary~\ref{cor:affineeffective}). A rational shift of an arbitrary real-valued conjugation-invariant polynomial in normalized projector entries gives the same affine conclusion, with unit minimum when the shifted profile is nonnegative and has a real zero.
\end{theorem}
\begin{proof}
Choose a positive rational $c>\max p$. The compact algebraic set of normalized Hermitian projectors is defined by rational polynomial equations in their real and imaginary parts. Rational compact positivity~\cite{Powers}, with equations treated as opposite weak inequalities, writes $c-p$ as a finite sum of rational polynomial squares on this set. Average the identity with its conjugate. Each square splits as the sum of the squares of its even and odd parts under conjugation. Replacing imaginary-coordinate factors by $(P_{ab}-P_{ba})/2$ instead of $(P_{ab}-P_{ba})/(2i)$, with the appropriate real signs in each monomial, makes even reads real and odd reads purely imaginary on Hermitian projectors, preserving their squared moduli. The resulting polynomials have real rational coefficients in projector entries.

Use the enlarged projector $P=vv^*$ of Theorem~\ref{thm:prodpoly}, with $v=\bigotimes_j x_j^{\otimes D_j}$ for unit $x_j$ and positive even $D_j$. Choose the $D_j$ large enough for all these reads and $D_j\ge2k_j$, where $(k_j,k_j)$ are the separately homogenized degrees of $p$. Homogenization by $x_j^\top y_j$ in the independent vector pairs expresses each polynomial as a linear read of $P$. Averaging a read with plus or minus its transpose makes it exactly even or odd on the full matrix space as appropriate. The real rational row matrix $L$ of these reads satisfies $L^\top L$ commuting with transpose and $\|LP\|^2=c-p$.

There is also a direct degree-controlled construction without compact positivity. Write $p=w^*Mw$, $w=\bigotimes_j x_j^{\otimes k_j}$, $M$ real rational symmetric: expand the independent monomials, using real coefficients by conjugation invariance and symmetrizing the coefficient matrix by reality of $p$. Take integer $c>\max(1,\|M\|)$ and a rational square factor $cI-M=R^\top R$. Then $c-p=\|Rww^*\|_F^2$. Read the entries of $Rww^*$ from the enlarged $P$ and split each read into transpose-even and transpose-odd parts; their squared moduli sum to the original squared modulus on Hermitian projectors. Thus degrees $D_j\ge2k_j$ suffice, with $D_j=2$ for a biquadratic on two factors. A rational LDL and four-square decomposition gives at most four times the matrix dimension many rows in $R$; the even and odd split at most doubles the number of entry reads. All subsequent matrix sizes and conormal solves are polynomial in this explicit enlarged dimension. This proves the asserted format bound; Corollary~\ref{cor:affineeffective} quantifies the small perturbation parameter.

For small positive rational $t$ set
\[
 \delta=\frac{2t}{1-ct^2},\quad h_0=\frac{1+ct^2}{1-ct^2},\quad
 A(Y)=(Y,\delta LY),\quad G=A^*A=I+\delta^2L^\top L.
\]
Here $h_0^2=1+c\delta^2>0$, and on the enlarged unit-projector manifold $\mathcal M$ we have
\[
 q(P)=\|AP\|^2=1+\delta^2(c-p(P)).
\]
The transpose symmetry ensures $GP$ Hermitian. Consider the prescribed value and complex-linear differential of a homogeneous cubic at these projectors,
\begin{equation}\label{eq:affinecov}
 F_\delta(P)=q^2/h_0,\qquad
 B_P[Y]=\frac{q}{h_0}\bigl(3\langle GP,Y\rangle+\tfrac12\langle\nabla_{\mathcal M}q,Y\rangle\bigr),
\end{equation}
where the inner product is complex Frobenius, linear in its second argument, and the gradient is in the original real Euclidean unit-projector metric. In the radial direction $Y=P$ this is $3q^2/h_0$. On Hermitian tangents $\langle GP,Y\rangle=dq[Y]/2$ and $\langle\nabla_{\mathcal M}q,Y\rangle=dq[Y]$, so the prescribed differential is $2q\,dq[Y]/h_0$. It therefore agrees with the desired value on radial and tangent directions.

The expression is the restriction of a rational homogeneous quadratic covector field in the old matrix coordinates. Indeed $q$ has paired degrees at most $k_j$ and $GP$ has paired degrees $D_j$. For a pair-homogenized polynomial $\widetilde q$ of degrees $(k_j,k_j)$ put $A_j=\partial_{y_j}\widetilde q(x,\bar x)-k_jq x_j$, which is perpendicular to $x_j$ by Euler. Let $w_j$ be the sum of enlarged tensor vectors obtained by replacing each one of the $D_j$ copies of $x_j$ by $A_j$. A source tangent $u_j\perp x_j$ has induced projector squared metric $2D_j\|u_j\|^2$ and differential $2\Re A_j^*u_j$. Thus the gradient formula gives $\nabla_{\mathcal M}q=\sum_j(w_jv^*+vw_j^*)/D_j$. Its paired degrees are at most $D_i+k_i$ (pad an equal degree shortfall in the differentiated block). Hence the gradient term times $q$ has paired degrees at most $D_i+2k_i\le2D_i$. Pad all terms to $(2D_i,2D_i)$ and split their monomials into two enlarged projector entries, interchanging independent variables for conjugate entries. These are rational linear lifts of a fixed finite coefficient space.

Write $S_0(Y)=\tfrac12[\tr(Y^3)+\tr((\Gamma Y)^3)]$, with the matrix compression $W_0=\{Y=P_HYP_H\}$ of Theorem~\ref{thm:prodpoly} applied subsequently. If $\ell(P)=p(P)$ is the homogeneous padded linear read, use
\[
 q_{\rm lin}(Y)=(1+c\delta^2)\tr Y-\delta^2\ell(Y),\qquad
 F_{\rm val}(Y)=S_0(Y)+\tr(Y)q_{\rm lin}(Y)^2/h_0-(\tr Y)^3.
\]
It has the desired value. The covector $B-dF_{\rm val}$ annihilates the complex cone tangent by the preceding radial and tangent agreement: as in Theorem~\ref{thm:prodpoly}, complex-span of the Hermitian tangents and radial direction, together with Zariski density, verifies this along the entire Segre--Veronese cone. Lemma~\ref{lem:globalconormal} gives a rational cubic in its ideal whose differential is the difference. At $\delta=0$ the prescribed differential is exactly that of $S_0$ on the cone. Use a fixed rational linear right inverse for the corrections of the coefficient differences, which are $O(\delta^2)$, to ensure that the resulting $F_\delta$ is coefficientwise $S_0+O(\delta^2)$.

The physical common factor space contains the subspace $A(W_0)$ with rational orthogonal projector $\Pi$ (a rational full-column basis times its inverse Gram). Define the symmetric core by polarizing $F_\delta$ of the first component of $\Pi Z$. Its high-amplitude lines retract to $A(W_0)$ by shrinking complementary coordinates and renormalizing, increasing amplitude. Identify lines there with lines in the old $W_0$ by the injective $A$. On this fixed product of projective spaces its amplitude is
\[
 \frac{|F_\delta(Y_1,Y_2,Y_3)|}{\prod_i\langle Y_i,GY_i\rangle^{1/2}}
\]
for old unit representatives and the symmetric polarization. On diagonal $P$ the amplitude is exactly $\sqrt q/h_0$. The derivative of the real normalized cubic on any old projective normal variation $Y$, common to the three slots, is
\[
 q^{-3/2}\Re B_P[Y]-\frac32\frac{q^2}{h_0}q^{-5/2}
                         2\Re\langle GP,Y\rangle=0,
\]
since the tangential gradient term pairs to zero. The amplitude there is real positive, so its squared-modulus derivative also vanishes. All three-slot variations summing to zero have derivative zero by symmetry of the numerator and denominator. These two types span the normal directions to the diagonal manifold in the old projective product metric. In particular we retain the \emph{old} normal fibers, not the orthogonal fibers for the changed metric.

The squared-amplitude function converges in $C^2$ on the fixed old projective domain to the unperturbed compressed trace cubic as $\delta\to0$, since $G\to I$ and the cubic coefficients converge. The normal Hessian bound of Theorem~\ref{thm:hess}, restricted to the smooth incidence manifold of Theorem~\ref{thm:prodpoly}, is uniformly positive on a small normal disk tube by compactness; its strict positivity persists for small $\delta$. The unperturbed strict outside gap also persists. The zero-section squared-amplitude deficit is exactly
\[
 1-q/h_0^2=\delta^2 p/h_0^2.
\]
Consequently the full profile is nonnegative, and all selected sublevels (choose $\delta$ sufficiently small for the bounded level window) are in the tube. The exact zero normal derivative and strict convexity on each disk imply that straight contraction lowers the deficit to the exact zero-section level and fixes that section. This works simultaneously at all thresholds. Zero deficit occurs only at a diagonal zero of $p$. In particular the core spectral norm is one over both fields, because there is a real zero. Negative levels are empty.

Apply Theorem~\ref{thm:filtered} with fixed positive cutoff below this selected band and divide by its calibration integer $h_1$, so the squared Frobenius norm is $1+h_1^{-2}$ and the row Grams are scalar identity. Apply the nearest-scalar array retraction of Lemma~\ref{lem:scalar}. The actual squared loss correspondence is now exactly
\[
 E(u)=1+\frac{\delta^2}{h_0^2h_1^2}u.
\]
All constructions and contractions are conjugation-equivariant and restrict to their real counterparts. For a rational real source point, $P$ and $AP$ are rational, and the nearest array on the rational product line is rational by the scalar projection formula, without requiring rational normalization square roots. The affine construction does not require a nondegenerate critical value. A rational shift making the source profile nonnegative gives the stated shifted form, with unit optimum when its zero set contains a real point.
\end{proof}

\begin{corollary}[Smooth constrained sources and compact parameter families]\label{cor:affinefamilies}
The exact all-level smooth-source conclusions (Theorems~\ref{thm:allpoly} and~\ref{thm:complexall}) admit the affine squared-loss map, with no loss of full symmetry, perfect conditioning or the two genuine field diagrams. For a compact rational real algebraic parameter base $K$, a fixed product of projective factors, and a rational-coefficient-in-parameter family $p_y$ of fixed projector degrees, pole-free on $K$, nonnegative with real zero in every fiber, there is one pole-free rational tensor-function family with identical scalar row Grams, unit squared optimum over both fields in every fiber, and one common positive rational affine slope. The same applies to the uniform smooth-source biquadratic compilers on their previously stated parameter scopes.
\end{corollary}
\begin{proof}
For the complex-source construction of Theorem~\ref{thm:complexall} the pre-transfer biquadratic already has exact reduced level $(v+c_0)/C_0$. For the real-source construction of Theorem~\ref{thm:allpoly}, first replace its nonlinear scalar read by the following exact raw read. In its normalized old affine graph, $F=f(P_x)+c_0$ is a rational-coefficient polynomial of the stored entries. On the whole real sphere of the constant old block norm choose rational $B>\sup|F|$. The two strictly positive polynomials $1\pm F/B$ admit rational sums of squares there by the same compact positivity argument used for the normal multipliers. Evaluate both lists by the already described normalized scalar-projector gates and form the rank-one normalized projector $Q$ on their concatenated vector by appending to a leading one, then deleting the leading coordinate and trace-normalizing. Its pre-normalization squared norm is exactly two on the graph. The affine linear entry read $S=B(\tr Q_{++}-\tr Q_{--})$ therefore equals $F$ exactly. All added blocks are uniquely and rational-analytically determined by the old graph, with positive normalizing traces and uniquely lifted differentials. Their reality constraints again kill the imaginary directions.

Treat this augmented observable graph as the old graph, including the new residuals in its Jacobian. Its exact tangent-kernel property and pure dimension give constant rank. Recompute the normal multipliers for $S$ by the same pseudoinverse formula and the same normalized linear reads; the odd multipliers vanish on the real graph by parity, with their squared residuals retained in the penalty. With the new constant full graph norm $C_0$, the identical compensated Hermitian quartic and normal-convexity proof now give exact reduced value $S/C_0=(f+c_0)/C_0$, not $r(f+c_0)/C_0$. The antisymmetric polarization gives a nonnegative rational Hermitian biquadratic $H$ on a full projective product, with the exact compatible retractions at these levels. Both fields here retract to the same real source. Choose $c_0$ to make the graph values nonnegative, and take $c_0=0$ for a nonnegative source with a real zero. Apply Theorem~\ref{thm:affine} to $H$ for the exact squared-loss law $1+a(v+c_0)/C_0$, with zero-shift unit optimum when applicable. This argument concerns the smooth-source hypotheses of these compilers, not arbitrary singular constrained sources.

In the uniform real-source variant the raw read above uses one $B$ and fixed rational SOS lists on the compact product of the algebraic parameter base with the old real sphere. Gate lifts and positive traces are uniform by compactness, and the same fiberwise constant-rank argument applies with the augmented graph under the stated smooth-source assumptions. For parameters of the full-product affine construction choose common rational $c>\sup_{K\times\mathcal M}p_y$. Rational compact positivity on the product of the algebraic base with the original normalized projector sets supplies one finite sum of squares. As in the compact algebraic family proof of Theorem~\ref{thm:paramheat}, clear nonvanishing coefficient denominators by the positive-product trick and divide by their squares afterward; thus the readings are rational and pole-free on $K$. Keep common degrees, cone conormal lift and fixed rational extension right inverse, and the same small rational $t,h_0$. Compactness makes the coefficient perturbation and tube estimates uniform, the matrix projection rational pole-free, and all contractions jointly continuous. The compact algebraic parameter symmetric Gram completion of that theorem has common calibration $h_1$, so the affine slope is common. Composition with an available uniform smooth-source biquadratic gives the stated extension, without assuming a uniform smooth chart for arbitrary jumping or singular sources.
\end{proof}

\begin{corollary}[Polynomial-bit affine realization in explicit degree]\label{cor:affineeffective}
The single-profile construction of Theorem~\ref{thm:affine} is deterministic polynomial-bit and polynomial-time in the rational coefficient input, bounded-window bits and the size of the explicitly ordered Segre--Veronese representation of degrees $D_j$, with positive even $D_j\ge 2k_j$. In particular an ordinary rational Hermitian biquadratic on two projective factors has such a construction of polynomial bit cost in its explicit matrix input, with $D_1=D_2=2$. This includes every level, the exact affine law, full symmetry, both fields, the common unit optimum in the nonnegative-real-zero case, and all-mode perfect conditioning. It does not give polynomial cost in a circuit representation of exponentially large degrees, nor a bit bound for the compact-positivity step of arbitrary constrained-source or parameter-family compilers.
\end{corollary}
\begin{proof}The full proof is in the included Proof Companion, 50, p.~55 (label \texttt{cor:affineeffective}).\end{proof}

\section{Smooth constrained sources and uniform families}
The full-product affine construction is combined with constrained-source compilers by first building a normalized projective gate graph, then imposing the original equations through a nonnegative Hermitian biquadratic. Exact normal stationarity is achieved using rational multipliers on the graph and a sufficiently large squared residual penalty. In the complex case odd-under-conjugation multiplier coordinates preserve the actual Hermitian graph; omitting their contribution would change the profile. The precise source hypotheses and both actual field loci are important. The full gate, positivity, residual and normal-neighborhood proofs are given in the Proof Companion, Sections 15--16 and 20.
\begin{theorem}[Arbitrary polynomial observables, including all degenerate levels]\label{thm:allpoly}
Let $X\subseteq\Pj^{n-1}_{\Q}$ have nonempty real locus and be smooth of pure dimension at its real points. Let $f(P_x)$ be any rational polynomial in entries of $P_x=xx^\top/(x^\top x)$, given for example by an arithmetic circuit. One fully symmetric rational perfectly flat cubic tensor realizes the entire sublevel diagram of $f$ on $X(\R)$, in its full compact range and a bounded surrounding interval, by compatible strong deformation retractions at explicitly transformed absolute error levels, over both fields with the same real source and same strictly increasing piecewise-rational level transformation. If $f\ge0$ on $X(\R)$ and has a zero, the squared optimum is exactly one over both fields and its optimizer space is precisely the source zero locus under the realization; any supplied rational zero gives a rational optimizer. No dimension or bit-size bound for this all-level construction, arbitrary singular-source result, or equality of the original and transformed numerical levels is asserted.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 25, p.~27 (label \texttt{thm:allpoly}).\hfill$\square$

\begin{theorem}[Arbitrary smooth projective source in both actual fields]\label{thm:complexall}
Let $X\subseteq\Pj^{n-1}_{\Q}$ be smooth of pure dimension at all its complex points, with nonempty complex locus. Let $f(P_x)$ be a real-valued rational polynomial or rational function in real and imaginary entries of the Hermitian projector $P_x=xx^*/\|x\|^2$, with rational coefficients, invariant under conjugation and without poles on $X(\C)$. There is one fully symmetric rational perfectly flat tensor whose actual array sublevels over each field retract simultaneously to the respective exact source sublevels on $X(\F)$, including degenerate levels, compatibly with real-to-complex inclusion. On the full compact source range and a bounded surrounding interval the common strictly increasing numerical map is
\[
 v\longmapsto1+\frac{2\kappa(v+c_0)/C-\kappa^2(v+c_0)^2/C^2}{h^2}
\]
with rational positive parameters $\kappa,C,h$ and a rational shift $c_0$ making the profile nonnegative in the relevant band. If $f\ge0$ on the complex source with a real zero, take $c_0=0$ to retain exact squared optimum one in both fields and precisely the respective source zero locus; negative surrounding levels are mapped continuously below one. A rational real zero gives a rational optimizer. This theorem realizes the actual complex source, rather than forcing the complex competitor to a real graph. It does not assert arbitrary singular-source filtrations or a dimension/bit bound for the construction.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 45, p.~47 (label \texttt{thm:complexall}).\hfill$\square$

By the direct composition in Corollary~\ref{cor:affinefamilies}, their numerical transforms can be replaced by one rational positive affine slope on the shifted observable, retaining the exact real and complex diagrams under the hypotheses stated there. Compact algebraic parameters admit uniform rational square decompositions and compact uniform tubes; no conclusion about arbitrary smooth graphs with jumping topology follows without the stated fiber assumptions.
\begin{theorem}[Compact algebraic parameter families]\label{thm:paramheat}
Let $K\subset\R^b$ be a nonempty compact real algebraic set defined over $\Q$, and $M(y)$ a real symmetric matrix of rational functions over $\Q$ with no poles on $K$. For the fixed product-space biquadratics $H_y(v)=v^*M(y)v$, the exact all-level construction of Theorem~21 of the Proof Companion (p.~23) can be made a single finite-format tensor family $T_y$, pole-free rational on $K$, with identical perfectly flat row Grams and a common numerical threshold map over the full fiber value ranges. Retractions vary continuously in the parameter as well as within each sublevel. If every $H_y\ge0$ has a real product zero, all tensor squared minima equal one, with rational optimizer at rational parameter and rational zero.

The same conclusion holds for the arbitrary polynomial real-source filtrations of Theorem~\ref{thm:allpoly} when the real source family $X_y$ is a smooth proper submersion of constant fiber dimension on an open neighborhood of $K$, with the given equations satisfying its fiberwise tangent criterion, and all data are joint rational polynomial circuits. The tensor family realizes the exact same real source filtration over both fields. No size bound for either parameter construction or arbitrary singular-source assertion is made.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 26, p.~30 (label \texttt{thm:paramheat}).\hfill$\square$

\begin{corollary}[Singular parameter bases and compact algebraic lifts]\label{cor:haus}
The smooth-source parameter assertion of Theorem~\ref{thm:paramheat} needs no smooth extension over a neighborhood of the compact real algebraic base. It holds if the nonempty real fibers have the same pure dimension, their equations satisfy the fiberwise tangent criterion at every real point, and their loci vary continuously in Hausdorff distance. The base may itself be singular.

For a compact basic-closed rational semialgebraic parameter base, or a supplied finite union of such compact pieces, these conclusions hold after a compact algebraic lift, with common numerical level map and fixed format/Grams on the lift. Every rational original parameter has a rational lifted parameter. This is not a rational-function tensor family directly on the original semialgebraic coordinates.
\end{corollary}
\noindent\emph{Proof.} See the included Proof Companion, 28, p.~32 (label \texttt{cor:haus}).\hfill$\square$

\begin{corollary}[Noncompact rational biquadratic parameter spaces]\label{cor:globalparam}
For any rational-function symmetric matrix $M(y)$ on its natural real parameter domain $\Omega$ (where denominators do not vanish), there is a fixed-format symmetric perfectly flat rational tensor family pole-free over all of $\R^b$, and a strictly increasing rational numerical level map for each admissible $y$, realizing all levels of the corresponding biquadratic profile. The map now permits an explicit positive rational parameter scaling. If every admissible profile is nonnegative and has a real zero, the family has exact squared optimum one.
\end{corollary}
\noindent\emph{Proof.} See the included Proof Companion, 27, p.~32 (label \texttt{cor:globalparam}).\hfill$\square$

\section{Semialgebraic diagrams and continuous reindexing}
The constructions so far give exact affine level profiles on full products and smooth constrained sources with potentially degenerate critical levels. At the general semialgebraic level, where only the diagram up to homotopy is prescribed, a different construction trades unrestricted topology for reindexing freedom. The following paired diagrams are natural zigzags of objectwise homotopy equivalences, not objectwise homeomorphisms. Detailed proofs of finite triangulated reductions, the common-critical-level construction, and the parameter-cell telescope are in the Proof Companion, Section 17, pp.~33--38.
\begin{theorem}[Finite diagrams, with one exact optimizer]\label{thm:persistence}
Let $K_1\subseteq\cdots\subseteq K_m$ be any finite nested semialgebraic sets (not necessarily closed or bounded), with nonempty last stage. Given any $\epsilon>0$, one fully symmetric rational perfectly flat tensor has exact squared optimum one over both fields and a unique rational best array. At common strictly increasing thresholds $u_j$, with $1<u_j<1+\epsilon$ for nonempty stages and $u_j<1$ for empty stages, its ordinary rank-at-most-one array sublevel diagrams over both fields are equivalent to $(K_j)$ by natural zigzags of objectwise homotopy equivalences, compatible with real-to-complex inclusion. Thus any finite sequence of maps of finite simplicial complexes is also realizable up to homotopy. Moreover every complex critical value below the largest selected threshold occurs at a real stationary nonzero rank-one array.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 29, p.~33 (label \texttt{thm:persistence}).\hfill$\square$

\begin{corollary}[Common genuine critical levels]\label{cor:criticallevels}
The nonempty finite stages of Theorem~\ref{thm:persistence} can instead be represented at weakly increasing thresholds $c_j$ that are genuine critical values of the squared error on the smooth manifold of nonzero rank-one arrays in both fields. If an inclusion is not a homotopy equivalence, its two thresholds are strictly separated.
\end{corollary}
\noindent\emph{Proof.} See the included Proof Companion, 30, p.~36 (label \texttt{cor:criticallevels}).\hfill$\square$

\begin{theorem}[Entire increasing semialgebraic source diagrams]\label{thm:semialgebraic}
Let $A_v\subseteq\R^k$, $v\in\R$, be inclusion-increasing with semialgebraic incidence $\{(x,v):x\in A_v\}$. Neither closedness, boundedness, nor continuity at jump values is assumed. There is one fully symmetric rational perfectly flat tensor of exact squared optimum one over both fields, with a strictly increasing bounded map $\eta:\R\to\R$, such that the entire source inclusion diagram and the actual error sublevel diagram at $\eta(v)$ are naturally equivalent by a zigzag of objectwise homotopy equivalences, compatible with real-to-complex inclusion. The map $\eta$ may be discontinuous.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 31, p.~36 (label \texttt{thm:semialgebraic}).\hfill$\square$

\begin{theorem}[One fixed tensor for all fibers of a semialgebraic parameter family]\label{thm:allfibers}
Let $P\subseteq\R^b$ and $E\subseteq P\times\R^k\times\R$ be arbitrary semialgebraic sets with $A_{y,v}=\{x:(y,x,v)\in E\}$ increasing in $v$ at each $y$. There is one fixed rational fully symmetric perfectly flat tensor, with exact squared optimum one and a unique rational optimizer over both fields, and a uniformly bounded semialgebraic map $\eta:P\times\R\to\R$ strictly increasing in $v$ for every $y$, such that for \emph{every} $y$ the entire inclusion diagram $(A_{y,v})_v$ is naturally equivalent by objectwise homotopy equivalence zigzags to the actual array-error sublevels at $\eta(y,v)$ over both fields, compatibly with real-to-complex inclusion. The nonempty stages can all occupy arbitrarily small positive slacks. Identifications can be chosen continuously in the parameter within each stratum and vertical cell of a finite semialgebraic decomposition. The map $\eta$ may jump in both variables; no cross-stratum total-space realization or polynomial size is asserted. In particular singular, nonclosed, or noncompact source and parameter sets are allowed.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 32, p.~37 (label \texttt{thm:allfibers}).\hfill$\square$

\begin{theorem}[Necessary conditions for continuous reindexing]\label{thm:contob}
Any increasing source diagram realized under a continuous nondecreasing threshold map into a real tensor's rank-one error filtration is right-stable: at each finite source level, inclusion to every sufficiently close larger source level is a homotopy equivalence. If the source is empty below its first nonempty value, that first nonempty value must map exactly to the tensor optimum. Even a compact semialgebraic source with continuous semialgebraic function and right-stable closed sublevels need not admit such a realization, irrespective of symmetry, dimension or conditioning. Moreover a new connected component appearing at a finite level, not hit by any earlier sufficiently close component, cannot be mod-two acyclic and noncontractible.
\end{theorem}
\begin{proof}
The proper semialgebraic error function on the closed rank-at-most-one cone has locally stable right sublevel inclusions, by its compact sublevel function triangulation and barycentric retraction, including the exact critical endpoint. Continuity and the natural equivalences give right stability. Continuity at a first nonempty stage forces the threshold to equal the minimum since smaller errors have empty sublevels. The filtration empty for $v\le0$ and a singleton for $v>0$ already violates right stability.

Every real best-array set is compact real algebraic (rank equations and one exact squared-loss polynomial equation). Any nonempty compact real algebraic set of positive real dimension $d$ has nonzero $H_d(-;\mathbb F_2)$: Sullivan's even-link theorem~\cite{Sullivan} implies an even number of top simplices incident to each codimension-one simplex in a semialgebraic triangulation (the link of its interior point is the join of a sphere of dimension $d-2$ with that finite set; for $d=1$ the finite set itself). Thus the sum of top simplices is a nonzero mod-two cycle, not a boundary. In dimension zero the set is finite. This argument also holds for every connected component, since it is clopen in the real algebraic set and has the same local links. Take the finite polyhedral mapping cone of a degree-three circle map, with $H_1(-;\mathbb Z)=\mathbb Z/3$ but reduced mod-two homology zero. It embeds in compact Euclidean semialgebraic space; its constant-zero function has that first nonempty sublevel. An optimizer set homotopy equivalent to it would be connected and mod-two acyclic, hence zero-dimensional and a point, a contradiction. The same obstruction applies to a later newly born component: its points all have error equal to the birth threshold, since any strictly lower value would already occur in earlier nearby levels by continuity. Such a component is a connected component of the compact real algebraic exact-loss fiber and the preceding homology argument applies.
\end{proof}

There are broad positive continuous-reindexing regimes, rather than an assertion that every closed singular filtration is continuously realizable. The Proof Companion develops simultaneous critical-level Morse transport (including critical values with multiplicity), algebraic component births, mixed-dimensional disjoint blocks, regular-threshold parameter rigidity and the independent-cell attachment construction, Section 18, pp.~39--44. The following precise cases are especially useful.
\begin{theorem}[Exact simultaneous critical levels without symmetry]\label{thm:moresharp}
For a smooth proper $f_r:\R^m\to[0,\infty)$ of minimum zero, and regular $b>0$ with all critical points below $b$ nondegenerate, one fully symmetric rational perfectly flat tensor of exact squared optimum one over both fields realizes its entire sublevel diagram up to $b$ by a continuous strictly increasing level map and compatible homotopy equivalences. Every critical source value maps to a genuine common critical error value, including simultaneous values with no symmetry hypothesis. If all source inclusions after $b$ are equivalences, extend to the entire axis with a bounded continuous strictly increasing threshold map.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 35, p.~39 (label \texttt{thm:moresharp}).\hfill$\square$

\begin{corollary}[Birth-only diagrams of algebraic homotopy types]\label{cor:birthonly}
Suppose an arbitrary increasing semialgebraic source diagram is right-stable, every transition injects on components, and each existing-component inclusion is a homotopy equivalence onto its target component. Assume every born component has the homotopy type of the connected real locus of a rational projective scheme. Then it admits continuous bounded strictly increasing reindexing into one rational fully symmetric perfectly flat tensor of unit squared optimum over both fields, with exact synchronized genuine critical birth levels. If a nonempty stage exists, the initial optimizer space is the disjoint union of earliest component models; the all-empty diagram uses thresholds below one.
\end{corollary}
\noindent\emph{Proof.} See the included Proof Companion, 38, p.~43 (label \texttt{cor:birthonly}).\hfill$\square$

\begin{proposition}[Regular-threshold parameter rigidity]\label{prop:rigid}
For a continuous fixed-format real tensor family $T(y)$ and continuous thresholds $u(y)$, if at $y_0$ the threshold lies below the zero-array error and is regular for the compact projective-direction profiled loss, the actual rank-one sublevel homotopy type is constant locally in $y$. For a finite ordered list of regular thresholds their nested diagrams are locally equivalent simultaneously. Complex regularity gives this over both fields with real-to-complex compatibility. Above the zero-array threshold the sublevels are locally star-shaped.
\end{proposition}
\noindent\emph{Proof.} See the included Proof Companion, 39, p.~43 (label \texttt{prop:rigid}).\hfill$\square$

\begin{corollary}[Continuous cellular attachments]\label{cor:cellular}
Let $\varnothing=K_0\subset K_1\subset\cdots\subset K_m$ be a finite simplicial filtration in which every simplex entering at stage $j$ has every proper face in $K_{j-1}$. Assume at least one vertex is present by the final stage. At arbitrary distinct ordered finite event values, the entire piecewise-constant closed-sublevel diagram of these complexes admits the continuous realization of Theorem~\ref{thm:moresharp}, with genuine common rational critical target levels and unit optimum in both fields. Its optimizers are precisely the rational points corresponding to the vertices in the first nonempty stage. Simultaneous independent attachments of different dimensions are allowed; arbitrary batches with new simplex faces introduced at the same stage are not asserted.
\end{corollary}
\noindent\emph{Proof.} See the included Proof Companion, 40, p.~44 (label \texttt{cor:cellular}).\hfill$\square$

\section{Symmetry and bit-robustness limits}
\begin{theorem}\label{thm:holo}
For every nonzero fully symmetric real cubic tensor, the complex first-factor lines of best rank-one arrays contain no nonconstant holomorphic disk. The same is true of the product lines of the first two factors. In particular the directions cannot contain a projective line as a complex algebraic subvariety.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 46, p.~51 (label \texttt{thm:holo}).\hfill$\square$

\begin{theorem}\label{thm:metricob}
If real and complex best-rank-one squared errors coincide, no nonzero fully symmetric real cubic realizes the squared-distance law $A(1-|x^*y|^4)$ on the standard real projective line, for any $A>0$.
\end{theorem}
\noindent\emph{Proof.} See the included Proof Companion, 47, p.~51 (label \texttt{thm:metricob}).\hfill$\square$

\section{Sharp coefficient-bit robustness in fixed format}
For fixed $N$ there is $C_N$ such that every nonzero rational tensor of format $N^3$, total coefficient bit length at most $L$, has simultaneous strong deformation retractions to the optimizer locus for squared-error slacks
\[
0\le\delta<\sigma^2 2^{-C_N(L+1)},
\]
where $\sigma$ is its spectral norm in the field used. This dependence is exponential and sharp in a fixed format.

Indeed on unit spheres, realifying complex factors, squared amplitude is a degree-six real polynomial. Its critical values are the projection to the value line of the Lagrange multiplier equations with sphere constraints, and agree with those on projective spaces by invariance under the sphere submersions. There are finitely many critical values because each semialgebraic connected component of the critical locus is piecewise-smooth path connected and its value constant. In fixed dimension, integer heights after clearing denominators are $2^{O_N(L+1)}$. Cylindrical algebraic decomposition, projecting to the value variable first, produces projection polynomials of bounded degree and height $2^{O_N(L+1)}$ by its bounded number of resultant/discriminant operations (see~\cite{BPR}). Each isolated critical value is a root of such a nonzero polynomial; bounded-degree integer root separation for their product, including the value coordinate, gives separation at least $2^{-O_N(L+1)}$. Also $\sigma^2\le N^3 2^{2L}$. Enlarging $C_N$ puts the stated relative slack below zero-array threshold and any positive critical loss.

After scalar retraction, negative gradient flow of $f=\sigma^2-|S|^2$ remains in its compact projective sublevel without positive critical values. The \L{}ojasiewicz inequality~\cite{Lojasiewicz} gives $\|\nabla f\|\ge c f^\theta$ with $\theta<1$ uniformly near the compact minimum set. It bounds the remaining trajectory length by $f^{1-\theta}/(c(1-\theta))$; outside this neighborhood compactness bounds gradient away from zero. Thus convergence is uniform, extending continuously at infinite time and fixing the minima. Reparametrize time by $s/(1-s)$ for the simultaneous strong retraction.

The two-point merge family in Proof Companion Section 13 (exact leading merge barrier, pp.~25--26) has fixed format and rational functions of bounded degree in $t$. Taking $t=2^{-\ell}$ costs $O(\ell+1)$ total bits and gives relative merge slack $3\,2^{-2\ell}+O(2^{-4\ell})$, since $\sigma^2=h^{-2}$. Choosing the largest $\ell$ accommodated by the linear bit bound gives matching worst-case scale $2^{-\Theta(L)}$ in that fixed format. Hence there is no uniform positive relative robustness bound even in that format.

\section{Exact full-axis criterion and the cone tip}
At the error of the zero array, rank-one line projection ceases to give a parametrization by product directions. The following different criterion retains the entire filtration and captures that terminal transition.
\begin{theorem}[Full-axis two-projector criterion]\label{thm:tipcriterion}
For $N>1$, let $W$ be a rational $N$-dimensional subspace of symmetric $N\times N$ matrices and let $P_W$ be its Frobenius orthogonal projector, extended complex linearly. On pairs of projective lines define
\[
 b_W([x],[y])=\frac{\|P_W(xy^\top)\|_F^2}{\|x\|^2\|y\|^2},\qquad
 \mu_\F=\max_{\Pj^{N-1}(\F)^2}b_W.
\]
For a rational basis $B_1,\ldots,B_N$ of $W$, put $H_{ab}=\tr(B_a^\top B_b)$ and
\[
 \mathcal L_W=\{U\in\Q^{N\times N}:\ \sum_a U_{ia}(B_a)_{jk}=\sum_a U_{ja}(B_a)_{ik}\ \forall i,j,k\}.
\]
Call $W$ admissible when $\mu_\R=\mu_\C=\mu\in\Q$ and some $U\in\mathcal L_W$ satisfies $UHU^\top=cI_N$ for $c=(N-\mu)^{-1}$. This is basis-independent. The paired full-axis real and complex ordinary rank-at-most-one squared-error diagrams of rational fully symmetric perfectly flat tensors of unit minimum squared error over both fields are precisely, up to commuting objectwise homotopy equivalences, the paired diagrams
\[
 \mathcal D_{W,\F}(e)=
 \begin{cases}\{b_W\ge N-e/c\},&e<Nc,\\ \{*\},&e\ge Nc,\end{cases}
\]
for admissible $W$, with inclusions before $Nc$, the unique map to the point across it, and identities thereafter. Thus composing with a common continuous increasing reindex gives an exact criterion including the cone tip.
\end{theorem}
\begin{proof}
A tensor in the statement has symmetric matrix slices $M_i=(T_{jki})_{jk}$ with $\langle M_i,M_j\rangle=c\delta_{ij}$ by flatness and full row rank, for rational $c>0$. Their rational span is $W$. Expansion in the orthogonal slice basis gives $\sum_i|x^\top M_i y|^2=c\|P_W(xy^\top)\|_F^2$, since the slice basis is real. With $x,y$ unit and $v=(x^\top M_i y)_i$, the maximum remaining contraction is $\|v\|$, on the line $[\bar v]$ when $v\ne0$. The squared norms are $c\mu_\F$ (spectral) and $Nc$ (Frobenius). Unit optimum over both fields gives the common rational maximum and $c=(N-\mu)^{-1}$. The slice coefficients in the chosen basis give the claimed conformal orientation $U$. Conversely such a rational $U$ gives $M_i=\sum_a U_{ia}B_a$; the equations exchange slots one and two and slice symmetry exchanges two and three, so full symmetry follows. The Gram equation gives flatness and the two norm computations give the unit minima. A basis change cancels between $U$ and $H$.

For $e<Nc$ put $\alpha=\sqrt{Nc-e}>0$. Scalar retraction identifies the actual error sublevel with the projective triple amplitude superlevel. For fixed first two lines of unit representatives $x,y$, $|z^\top v|\ge\alpha$ implies $v\ne0$. Orthogonally decompose $z=z_\parallel+z_\perp$ with $z_\parallel$ on the line $[\bar v]$. The path $[z_\parallel+(1-s)z_\perp]$, $0\le s\le1$, preserves the nonzero numerator while decreasing the normalization denominator; hence it increases amplitude and yields a strong retraction onto the graph of $[\bar v]$ over the asserted pair superlevel. It is independent of phases and equivariant under conjugation. At $e\ge Nc$ the actual sublevel is star-shaped about zero. The map from actual arrays to the first two lines below $Nc$ and to the point at and above it commutes at every threshold, including the crossing. Each map is a homotopy equivalence by these retractions. Empty initial levels cause no exception.
\end{proof}

\begin{theorem}[Exact full-axis metric model]\label{thm:metricbundle}
For each admissible $W$ and $c$ of Theorem~\ref{thm:tipcriterion}, the entire paired actual array filtration, with the ambient Frobenius chord metric at every numerical error, has an exact model as follows. Over $([x],[y])\in\Pj^{N-1}(\F)^2$ take the rank-$N$ vector bundle with fiber $\ell_x\otimes\ell_y\otimes W_\F$ and section
\[
 s_W([x],[y])=\frac{x\otimes y\otimes\overline{P_W(xy^\top)}}{\|x\|^2\|y\|^2}.
\]
The sublevel at $e$ consists of the closed fiberwise disks
\begin{equation}\label{eq:diskmodel}
 \|z-\sqrt c\,s_W([x],[y])\|^2\le e-Nc+c b_W([x],[y]),
\end{equation}
with negative squared radii interpreted as absent fibers. Below $Nc$ no zero vector occurs; at and above $Nc$ identify the entire zero section to one point. Equip the quotient with the metric $\|z-z'\|$ in the tensor space $\F^N\otimes\F^N\otimes W_\F$. This model is naturally isometric to the actual array diagrams of \emph{every} rational conformal orientation of $W$. In particular these orientations have identical full metric diagrams, not merely matching homotopy types.
\end{theorem}
\begin{proof}
The bundle maps onto the full rank-at-most-one cone in the displayed space by $([x],[y],z)\mapsto z$. Nonzero decomposables determine their first two lines uniquely; the zero section is the only identified set. The map is continuous and proper because the base is compact and bounded array norm bounds the bundle vectors. It induces the claimed homeomorphism and chord metric on the quotient. The section is independent of the choices of nonzero representatives and is conjugation-equivariant. Its squared norm is $b_W$.

Choose a real orthonormal basis $e_i$ of $W$ and define $C_W=\sum_i e_i\otimes e_i$ with the first $e_i$ a matrix in the first two slots and the second a vector in the third. This is basis-independent, with squared norm $N$; in a rational basis it is $\sum_{ab}(H^{-1})_{ab} B_a\otimes B_b$. Its orthogonal projection onto a bundle fiber is exactly $s_W$. Pythagoras gives the fiberwise error of approximation to $\sqrt c\,C_W$ as $Nc-c b_W+\|z-\sqrt c\,s_W\|^2$, and its value at the common zero is $Nc$. This is precisely \eqref{eq:diskmodel}. For an actual orientation with slices $M_i$, the real orthogonal isomorphism $J:W\to\R^N$ sending $M_i/\sqrt c$ to the standard basis has $(I\otimes I\otimes J)\sqrt c\,C_W=T$. Its complex-linear extension and real restriction give the required isometries simultaneously at every level and respect the inclusions. No choice of rational orthonormal frame is necessary; the original oriented tensor is rational by admissibility.
\end{proof}

\begin{theorem}[Complete full-axis metric classification]\label{thm:metricorbit}
For two tensors $T,T'$ of Theorem~\ref{thm:tipcriterion} in format $N^3$, the following are equivalent:
\begin{enumerate}
\item Their paired real and complex full-axis metric sublevel diagrams at identical numerical errors are naturally isomorphic by bijective Frobenius chord isometries.
\item The same holds for the real diagrams alone.
\item $T'=(O_1\otimes O_2\otimes O_3)T$ with real orthogonal $O_i$.
\item Their real slice spans satisfy $W'_\R=O_1W_\R O_2^\top$ with real orthogonal $O_1,O_2$.
\end{enumerate}
For differing formats such an isomorphism already forces equal $N$. This is an exact metric classification, not a criterion for merely homeomorphic or homotopy-equivalent full diagrams, and does not require the isometries themselves to be rational.
\end{theorem}
\begin{proof}
The first condition implies the second. The union of the coherent real isometries over increasing thresholds is a surjective chord-isometry $f$ of the full real rank-at-most-one cones: every point lies in some finite-loss sublevel. It preserves loss values exactly by membership at every threshold. Such a chord-isometry extends to an ambient affine Euclidean isometry. Indeed zero and elementary tensors are affinely spanning, and distances determine the Gram matrix of their differences, so images of these points determine an affine orthogonal map. If formats differ, affine independence of these distance Gram matrices in both directions already forces identical ambient dimensions. Every further point is determined by its distances to the affinely independent spanning image points, hence $f$ agrees with this affine map everywhere on the cone.

Write that map as $OX+b$. By scaling a cone point by $s>0$, applying the map and dividing by $s$, then letting $s\to\infty$, closedness gives that $O$ carries the cone into itself; the inverse gives equality. Translation by $b$ must therefore preserve the cone. If $b\ne0$, it is rank one since zero belongs to the cone. Choose another nonzero decomposable array with first and second lines independent of those of $b$; their sum has rank-two first-mode flattening. This contradiction gives $b=0$.

For clarity we include the required special case of the classical linear decomposable-tensor preserver classification~\cite[Theorem 3.5]{Westwick}. Two independent decomposables have decomposable sum only if they share at least two factor lines, by flattening in one of any two differing modes. Any linear subspace of dimension at least two contained in the cone is therefore contained in one maximal fiber varying only one factor, with other two lines fixed: choose two independent vectors, differing in exactly one mode; a third differing in another mode would violate the sum criterion with at least one of them. Such maximal subspaces form three disjoint compact connected families in the Grassmannian, each parametrized by two real projective spaces, and these are precisely their connected components when $N>1$. The orthogonal $O$ permutes these three types. After composing a slot permutation, it fixes the types. Its induced projective product map then has its $i$th output depending only on the $i$th input line, since changing another coordinate changes only that coordinate of the output. Its restriction on a fixed type-$i$ fiber is an ordinary orthogonal map $O_i$ after unit representatives of the other two lines are chosen. Compose inverses of their tensor product; the resulting linear orthogonal map fixes every decomposable line. Its action on unit decomposables is multiplication by a sign, continuous on the connected image of $(S^{N-1})^3$, hence constant. Absorb the sign. Thus $O$ is a product of three orthogonal maps and a slot permutation.

Loss preservation gives $\|OX-T'\|^2=\|X-T\|^2$ on the whole cone. At zero the tensor norms agree, so expansion gives $\langle OX,T'\rangle=\langle X,T\rangle$ on a spanning set. Thus $T'=OT$. Move the permutation to the input side, where it fixes fully symmetric $T$. This proves the third condition. It implies the first by real and complex orthogonal extension, and the fourth by the matrix slice transformation (third-mode mixing only changes basis).

Conversely if $W'_\R=O_1W_\R O_2^\top$, the first-two-factor change preserves the pair-profile maxima, so the Gram scalar $c$ is the same. The transformed orthonormal slice frame $O_1M_iO_2^\top/\sqrt c$ and the primed slice frame are orthonormal bases of $W'$, differing by real orthogonal mixing $O_3$. This yields the third condition. In particular the full metric diagram, unlike the flat spectra and known minimum alone, completely determines the local orthogonal orbit of the tensor. If the first two orthogonal changes happen to be rational, the mixing entries are rational as well, by inner products of rational transformed slices divided by $c$; no rational-coordinate converse is asserted.
\end{proof}

\begin{theorem}[Terminal rigidity]\label{thm:terminal}
For every tensor in Theorem~\ref{thm:tipcriterion}, sufficiently close levels strictly below $Nc$ have constant paired homotopy type and inclusion homotopy equivalences. Their types are those of
\[
 B_\F=\Pj^{N-1}(\F)^2\setminus\{([x],[y]):x^\top M_i y=0\ \forall i\}.
\]
The complex space is simply connected with $H_2(B_\C;\mathbb Z)\cong\mathbb Z^2$. The real space is path connected with $\dim H^1(B_\R;\mathbb F_2)\ge2$. Both become contractible at the cone tip. The complement topology conclusions hold with full unfolding row rank in all modes instead of symmetry or flatness (same format $N>1$).
\end{theorem}
\begin{proof}
The normalized squared contractions form a nonnegative continuous semialgebraic function on the compact projective product. Triangulate it to be piecewise linear after an increasing scalar change. In the complement of its zero set, the barycentric mass of positive-value vertices is nonzero. Drop the coordinates of zero-value vertices and normalize the positive ones; the straight interpolation in the simplex increases function value, is continuous across faces, and retracts onto the subcomplex on the positive vertices. The minimum positive vertex value is positive. Therefore inclusion of each sufficiently low positive superlevel into the complement is a homotopy equivalence, compatibly at all intervening levels. Use the smaller threshold in the two fields. The maps to the complements are inclusions, so respect the real-to-complex structure.

The complex common-zero locus of the bilinear contractions has codimension at least two, or is empty. Otherwise a common irreducible divisor in the product of projective spaces gives a common bihomogeneous factor of the nonzero contractions. The only possibilities are bidegrees $(1,0),(0,1),(1,1)$: the first two would force row rank one of the first or second unfolding, and the third would force row rank one of the remaining unfolding. This is impossible. In a smooth Whitney stratification all these strata have real codimension at least four in the complex product. Relative smooth approximation and transversality allow spheres of dimension at most two and homotopies between them of dimension at most three to avoid the strata, keeping boundary data in the complement fixed. Thus inclusion induces isomorphisms on $\pi_1,\pi_2$ and the complement is path connected. The ambient complex product is simply connected with $\pi_2=\mathbb Z^2$, giving the stated $H_2$ by Hurewicz. Over the reals the common-zero locus has real codimension at least two by comparison of real dimension with complex dimension. The same transversality on paths and loops gives path connectedness and surjectivity on $\pi_1$ onto the real projective product. Pullback injects ambient $H^1(-;\mathbb F_2)$, of dimension two, into complement cohomology. Star-shapedness at the error of zero finishes the proof.
\end{proof}

\begin{theorem}[Arithmetic recognition of an orientation]\label{thm:orientation}
To test the conformal orientation in Theorem~\ref{thm:tipcriterion} at a prescribed positive rational $c$, first test if $\mathcal L_W$ contains an invertible matrix. If so choose rational invertible $U_0$, form the symmetric tensor $S$ with slices $\sum_a(U_0)_{ia}B_a$, put $G=U_0HU_0^\top$, and compute
\[
 Z(S)=\{A:(A\otimes I\otimes I)S=(I\otimes A\otimes I)S=(I\otimes I\otimes A)S\}.
\]
This is a rational commutative unital algebra. An orientation exists precisely when it is transpose-closed and contains $G$, and in its product-of-number-fields decomposition every coordinate of $cG^{-1}$ is a square in its factor if transpose is trivial there, or a relative norm to its fixed field otherwise. The factors are respectively totally real fields or totally imaginary quadratic extensions of totally real fields.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 55, p.~61 (label \texttt{thm:orientation}).\end{proof}

\begin{theorem}[Dimension-dependent terminal connectivity]\label{thm:terminalrank}
In the fully symmetric flat case, the complex common-zero locus has codimension at least $d=1+\lfloor2N/3\rfloor$, or is empty. Thus the inclusion of its complex complement into the corresponding projective product induces isomorphisms on $\pi_i$ for $1\le i\le2d-2$ and a surjection on $\pi_{2d-1}$. The real inclusion induces isomorphisms for $1\le i\le d-2$ and a surjection on $\pi_{d-1}$. These use basepoints in the path-connected complements.
\end{theorem}
\begin{proof}The full proof is in the included Proof Companion, 56, p.~62 (label \texttt{thm:terminalrank}).\end{proof}

\begin{corollary}[Effective prescribed-profile recognition]\label{cor:effectivetip}
Given a rational basis of a proposed $W$, admissibility is decidable, and in the affirmative case a rational tensor realizing its entire paired diagram including cone tip is constructible by a terminating algorithm. No complexity bound is claimed.
\end{corollary}
\begin{proof}The full proof is in the included Proof Companion, 57, p.~63 (label \texttt{cor:effectivetip}).\end{proof}

\begin{corollary}[Finite matching for genuine cone-tip crossings]\label{cor:tipmatch}
Consider a paired inclusion-increasing semialgebraic source diagram, right-stable as in Theorem~\ref{thm:contob}. Call a finite parameter essential if inclusion from a sufficiently close smaller parameter is not a homotopy equivalence in at least one field. A genuine crossing (values strictly below and at or above the cone tip) under a common continuous nondecreasing threshold map into a tensor of Theorem~\ref{thm:tipcriterion} exists exactly when its finite essential-parameter diagram, including a representative in the initial cell, is naturally objectwise homotopy equivalent to that of a nonempty consecutive block of essential parameters of some admissible $\mathcal D_W$, ending at $Nc$, with a representative in the immediately preceding cell. All equivalences preserve the paired structure when prescribed. A common bounded continuous strictly increasing map then suffices.
\end{corollary}
\begin{proof}The full proof is in the included Proof Companion, 58, p.~63 (label \texttt{cor:tipmatch}).\end{proof}

\begin{corollary}[Complete continuous criterion for a common source]\label{cor:commontip}
If one source diagram must be naturally homotopy equivalent to both genuine real and complex error diagrams at a common continuous nondecreasing reindex, the image cannot genuinely cross or approach the cone tip from below. The following are equivalent: (i) such realization by a rational fully symmetric perfectly flat unit-minimum tensor on the full threshold axis; (ii) such realization in a bounded window uniformly below the zero-array error; (iii) common continuous natural equivalence to the projector-polynomial diagram of Corollary~\ref{cor:polycriterion} in a bounded value window. The same equivalence holds with strictly increasing maps throughout.
\end{corollary}
\begin{proof}
Immediately below the tip the complex sublevels are simply connected while the real ones have nonzero first mod-two cohomology, by Theorem~\ref{thm:terminal}; they cannot be equivalent to a common space. A continuous map has connected image, hence lies uniformly below that forbidden interval, or entirely at and above the tip. In the former case an unbounded negative tail can be compressed by a continuous strictly increasing change identical at errors at least one, taking smaller errors to a bounded interval below one; those sublevels are empty. In the latter case every source object is contractible, and the unique maps to a point give a natural equivalence to a constant point diagram. The constant zero polynomial on a product of zero-dimensional projective spaces, followed by bounded increasing reindex into its nonempty region, realizes this uniformly below a cone tip. Thus (i) implies (ii); (ii) and (iii) are equivalent by Corollary~\ref{cor:polycriterion}, and (ii) implies (i). Strict increase is preserved when required. A discontinuous monotone map going from below to above the tip must instead skip its entire nonempty left interval of unequal real/complex types.
\end{proof}

\subsection{Rigidity from one positive-slack metric level}
\begin{theorem}[A single relaxed metric level is rigid]\label{thm:singlemetric}
Let $T,T'$ be arbitrary real three-way tensors, all mode dimensions at least two, possibly of different formats. Give each ordinary rank-at-most-one squared-error sublevel its ambient Frobenius chord metric. For any $e>\min_{\rank X\le1}\|X-T\|_F^2$ and $e'>\min_{\rank X\le1}\|X-T'\|_F^2$, the two sublevels at $e,e'$ are bijectively isometric if and only if $e=e'$, the formats agree up to slot permutation, and $T'$ is obtained from $T$ by that permutation and real local orthogonal transformations. Every such isometry extends to the corresponding ambient orthogonal rank-one cone preserver. Neither the numerical threshold nor the format needs to be supplied to the isometry.

For the fully symmetric flat unit-minimum tensors of Theorem~\ref{thm:tipcriterion}, this means that one arbitrary real metric level strictly above one, even below the cone tip, determines the entire paired numerical metric filtration, equivalently the slice-plane orbit in Theorem~\ref{thm:metricorbit}. The conclusion can fail at the exact minimum.
\end{theorem}
\begin{proof}
A positive-slack sublevel contains nonzero arrays of strictly smaller error, and thus the images of a nonempty open set of real factor tuples $x,y,z$ under $x\otimes y\otimes z$. In particular it affinely spans its ambient tensor space: an affine functional vanishing there pulls back to a polynomial of degree at most three vanishing on an open set, hence vanishes on the entire cone, including zero and elementary tensors. The same holds for the primed sublevel. A bijective chord-isometry therefore forces equal ambient dimensions (distance Gram matrices of affine bases in both directions). Images of an affine basis determine an ambient affine Euclidean isometry $F(X)=OX+b$; distances to these basis images uniquely determine the isometry at every sublevel point.

All two-by-two flattening minors of $F(x\otimes y\otimes z)$ are polynomials of total degree at most six in the factors. They vanish on the nonempty open set of tuples, hence identically. The rank-one minors cut out the rank-at-most-one cone, so $F$ carries the entire first cone into the second. Apply the same argument to its inverse and the primed open subset to get equality of cones. Scaling gives $O$ carrying the cones onto one another, and translation by $b$ preserves the target cone. As in Theorem~\ref{thm:metricorbit}, $b$ must be zero: otherwise add to the nonzero simple $b$ another array differing in two factor lines. By the linear decomposable-tensor preserver argument there, or Westwick~\cite[Theorem 3.5]{Westwick}, $O$ is a product of real orthogonal maps times a permutation. The same argument allows differing formats: connected families of maximal linear fibers are permuted, with dimensions preserved, so the corresponding mode dimensions agree. Restriction to a fiber gives its orthogonal factor map.

Consequently compare the two sublevel sets after applying $O^{-1}$, with targets $T$ and $U=O^\top T'$. For any real unit decomposable array $u$, the signed line $\{tu:t\in\R\}$ meets the first level in the interval centered at $\langle T,u\rangle$, with squared radius
\[
 e-\|T\|_F^2+\langle T,u\rangle^2,
\]
or is disjoint if this expression is negative. Since the minimum is $\|T\|_F^2-\max_u\langle T,u\rangle^2$, strict positive slack gives a nonempty open set of directions with positive radius. Equality of the actual line intervals gives $\langle U,u\rangle=\langle T,u\rangle$ on this set. Such directions span the ambient space by the same factor-polynomial identity argument. Thus $U=T$, and equality of the interval radius on any of these lines gives $e'=e$. Conversely product-orthogonal equivalence with the same threshold provides the required isometries. Complex-linear extension and Theorem~\ref{thm:metricorbit} give the paired assertion.

For sharpness even in the symmetric flat class, take the scalar cubic core $xyz$, uniquely maximizing on its old product line. The symmetric filtered completion permits any $c$ in the fixed range $[C,2C+3]$ with unchanged auxiliary sizes, and the strict shrinking inequalities are uniform in that range. Choose the common format $N$ sufficiently large and two integers $h_1=\lceil\sqrt{CN}\rceil$, $h_2=h_1+1$, so both $c_i=(h_i^2+1)/N$ lie there. Complete separately at these rational Gram scalars, using the same reserved square-factor slots and cutoff. Both unscaled completions retain norm one and the unique maximizing line. Divide by $h_i$: both resulting rational fully symmetric perfectly flat tensors have minimum squared error one and singleton optimizer sets, but their spectral norms $1/h_i$ and squared Frobenius norms $1+h_i^{-2}$ differ. Thus their exact-minimum metric levels are isometric but the tensors are not orthogonally equivalent.
\end{proof}

\begin{corollary}[Polynomial-size exact boundary-marked metric witness]\label{cor:finitelevel}
For a fixed format $n_1\times n_2\times n_3$ as above, a target $T$ and any strictly relaxed level $e$, there is a set of
\[
 O((n_1+n_2+n_3)^6+n_1n_2n_3)
\]
arrays in that level, with a distinguished subset lying on the exact loss-$e$ fiber, with the following property. If an exact distance-preserving map of those arrays into the loss-$\le e'$ sublevel of any $T'$ in the same format takes every distinguished point to loss exactly $e'$, then $e'=e$ and the tensors are product-orthogonally equivalent up to a slot permutation. In equal format $N^3$ the sample has size $O(N^6)$. This is a choice of finite exact real samples with boundary marks, not a rational-bit construction, an assertion about arbitrary unlabeled samples, or stability under approximate distances.
\end{corollary}
\begin{proof}
Let $m=n_1+n_2+n_3$ and choose a strictly feasible factor tuple $z_0$. For sufficiently small $h>0$, all factor tuples $z_0+h\alpha$ with $\alpha\in\mathbb N^m$, $|\alpha|\le6$, give strictly feasible arrays. Include those arrays in the sample. The simplex grid is unisolvent for polynomials of total degree at most six: use the basis of falling-factorial polynomials $\prod_i\binom{(z_i-z_{0i})/h}{\beta_i}$, $|\beta|\le6$. Their evaluations at the grid are triangular in total degree and coordinate order, with diagonal one. Hence vanishing on the grid implies the zero polynomial.

As before this sample affinely spans the ambient space (pull back affine functionals, of degree at most three). A distance-preserving image determines an ambient affine orthogonal map agreeing on the sample. All flattening minors composed with that map and the product parametrization have degree at most six, vanishing on the grid; hence the map sends the entire rank-one cone into itself. It sends it onto itself as well. Indeed complexify the polynomial identity. The complex rank-one cone is closed and irreducible, parametrized by simple products, so an invertible affine image is a closed irreducible subset of the same dimension contained in the cone and must equal it. Taking real loci gives equality of real cones (a real nonzero rank-one array factors over the reals by a pivot entry). The scaling and translation argument of the preceding theorem then gives a product orthogonal map $O$ up to permutation and no translation.

Finally choose $n_1n_2n_3$ linearly independent unit decomposable directions $u_i$ from the open set of positive-radius line sections. Include and mark the two boundary endpoints $t_{i,+}u_i,t_{i,-}u_i$ of each interval. They are distinct and $t_{i,+}+t_{i,-}=2\langle T,u_i\rangle$. Their images under $O$ both have error $e'$ by the boundary condition. Subtracting their squared losses gives
\[
 (t_{i,+}-t_{i,-})(t_{i,+}+t_{i,-}-2\langle T',Ou_i\rangle)=0.
\]
Thus $\langle T',Ou_i\rangle=\langle T,u_i\rangle$ for a basis, proving $T'=OT$. One boundary equality gives $e'=e$. The grid has $\binom{m+6}{6}$ points and we added at most two per basis direction, giving the bound.
\end{proof}

\section{Examples and scope}
The rational scheme $x^2=2y^2$ in $\Pj^1$ yields exactly two real optimizers defined over $\Q(\sqrt2)$, neither rational. A rational point yields one rational optimizer, and a projective line a circle of real optimizers; these three admit identical spectra and a common rational limit.

Flat unfolding spectra~\cite{HOSVD} do not isolate optimizers, consistently with tensor hardness~\cite{HillarLim}. Unlike quiver Grassmannian universality~\cite{Reineke}, these are Euclidean optimizer loci. We assert neither arbitrary full eigenschemes nor exact homeomorphic or onto numerical realization of arbitrary source filtrations.

\section*{Index to the included Proof Companion}
The full source and PDF accompanying this article carry the title \emph{Universality and barriers for flat-spectrum symmetric tensors}. Their numbering is independent of this focused article. The key proof locations are as follows; the source labels identify the results even if pages are reflowed. All additional theorem statements in this article with a deferred proof explicitly cite their companion location.\par
\begin{center}\small
\begin{tabular}{p{.51\linewidth}p{.18\linewidth}p{.20\linewidth}}
\hline
Topic & Companion numbers & Pages\\\hline
Trace detector, Gram completion, circuit scheme and size bounds & 1--9 & 2--11\\
Relative families, metric and canonical stationary geometry & 10--13 & 11--16\\
Functorial selectors, stars and finite categories & 14--17 & 16--21\\
Filtered completion, exact biquadratic and limiting landscapes & 18--23 & 21--26\\
Smooth real, compact/noncompact parameter families & 24--28 & 26--33\\
Semialgebraic diagrams and genuine critical levels & 29--32 & 33--38\\
Continuous reindexing, births and Morse/handle transport & 33--40 & 38--45\\
Global conormal, smooth complex source, symmetry obstructions & 41--47 & 45--51\\
Exact affine profiles and explicit-degree bit bounds & 48--50 & 51--57\\
Cone tip, slice orbit, arithmetic recognition and single-level rigidity & 51--61 & 58--66\\
\hline
\end{tabular}\end{center}

\end{document}